\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amscd,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage{enumitem,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfkeywords={Diophantine approximation, thin sets, Hilbert irreducibility, Hurwitz spaces, continued fractions, rational points},pdftitle={Rational approximation in thin sets and Hilbert specialization},pdfsubject={Diophantine approximation in thin sets and Hilbert irreducibility},pdfauthor={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PP}{\mathbb P}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\muthin}{\mu_{\mathrm{thin}}}
\newcommand{\hhat}{\widehat h}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\End}{End}
\allowdisplaybreaks[1]
\makeatletter
\def\@bibtitlestyle{\section*{\refname}}
\makeatother
\title[Approximation in thin sets]{Rational approximation in thin sets\\ and Hilbert specialization}

\author{Lei Song}
\date{}

\begin{document}
\begin{abstract}
We study the largest exponent with which a real algebraic irrational can be approximated by rational numbers in a fixed thin set. It is $2$ for quadratics, $3/2$ for cubics and $1$ in degree at least five. In degree four the exponent depends only on the $j$-invariant of the double cover branched at the conjugates. We realize $1$ and the six largest possible values, and characterize the maximum $4/3$ by a rational $3$-isogeny. For each remaining candidate value only finitely many $j$-invariants can occur. We also bound the number of quartics whose exponent exceeds $1$ by a fixed amount. In shrinking intervals we prove sharp counting bounds for thin sets and obtain an asymptotic formula with a power saving for specializations with a prescribed Galois subgroup whenever the count grows as a positive power of the height. In particular, the continued fraction convergents of every real algebraic number of degree at least three form a universal Hilbert set.
\end{abstract}
\maketitle

\section{Introduction}

Can infinitely many truncations of the continued fraction of $\sqrt[3]{2}$ be rational squares? The squares are dense on the positive real axis, yet the answer is no. The reason lies in how quickly the truncations approach their limit.

To see the point, write a real algebraic irrational as $\alpha=[a_0;a_1,a_2,\ldots]$. The integers $a_j$ are its \emph{partial quotients}, and its \emph{$n$-th convergent} is
\[
 t_n=\frac{p_n}{q_n}=[a_0;a_1,\ldots,a_n],\qquad q_n>0.
\]
We have $|\alpha-t_n|<q_n^{-2}$. If $\alpha>0$ and $t_n=(u/v)^2$ with $u,v$ coprime and positive, then $q_n=v^2$ and $|u/v-\sqrt\alpha|\ll_\alpha v^{-4}$. For $\alpha=\sqrt[3]{2}$, Roth's theorem immediately rules out infinitely many such squares.

What happens if we replace the squaring map by an arbitrary cover of the line? A ramified map can turn an ordinary rational approximation on the source into an unusually close one on the target. The cost is an increase in height. We ask how far ramification can compensate for this increase when the map is defined over $\Q$. The answer depends on the degree of $\alpha$, and in degree four it detects arithmetic properties of an elliptic curve.

\subsection{The optimal exponent}
For $t=p/q$ in lowest terms with $q>0$, put $H(t)=\max\{|p|,q\}$. A set $M\subseteq\Q$ is \emph{thin} if, apart from finitely many points, it is contained in a finite union of images of rational points under covers of $\PP^1$ of degree at least two over $\Q$. Let $\mu_M(\alpha)$ be the supremum of those $v>0$ for which $|\alpha-t|<H(t)^{-v}$ holds for infinitely many $t\in M$, with value zero if no such $v$ exists. We study
\[
 \muthin(\alpha)=\sup_{M\ \mathrm{thin}}\mu_M(\alpha).
\]
Each set $M$ is fixed as the height grows. Without the thinness condition the exponent is always $2$ by Roth's theorem and the convergent inequality.

For $\sqrt2$ the convergents satisfy $p^2-2q^2=\pm1$, so they all lift to the two conics $x^2-2=\pm y^2$ via $(x,y)=(p/q,1/q)$. Can any fixed finite family of covers do the same in higher degree?

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:degree-profile}
Let $m=[\Q(\alpha):\Q]$. The supremum defining $\muthin(\alpha)$ is attained by the image of a single rational map defined over $\Q$ of degree at least two. Its value is the same at every real conjugate of $\alpha$. More precisely,
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item if $m=2$, then $\muthin(\alpha)=2$,
\item if $m=3$, then $\muthin(\alpha)=3/2$,
\item if $m=4$, then $\muthin(\alpha)$ is either $1$ or $1+1/r$ for some odd $r\ge3$,
\item if $m\ge5$, then $\muthin(\alpha)=1$.
\end{enumerate}
\end{theorem}

Here is the reason for the distinction in degree four. On a real branch of local degree $e$ of a rational map of degree $r$, the approximation exponent is $2e/r$. Every conjugate of the preimage contributes $e-1$ to the ramification divisor. As soon as $2e>r$, Riemann--Hurwitz leaves room for at most four conjugates. When there are four, they account for the whole divisor. Thus a question about approximation becomes an existence question for covers with four prescribed branch values.

\subsection{Quartic irrationals}
Let $P_\alpha$ be the monic minimal polynomial of a real quartic irrational. We write $E_\alpha$ for the smooth projective model of $y^2=P_\alpha(x)$, with either of its two rational points at infinity as origin. Put $j_\alpha=j(E_\alpha)$.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:quartic-main}
For real quartic irrationals the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item The number $\muthin(\alpha)$ depends only on $j_\alpha$.
\item The conditions $\muthin(\alpha)>6/5$, $\muthin(\alpha)=4/3$ and the existence of a $3$-isogeny of $E_\alpha$ over $\Q$ are equivalent. The values at $j_\alpha=0$ and $1728$ are $4/3$ and $6/5$, respectively.
\item Each of the values
\[
 1,\quad \frac43,\quad\frac65,\quad\frac87,\quad\frac{10}{9},\quad
 \frac{12}{11},\quad\frac{14}{13}
\]
occurs for infinitely many distinct $j_\alpha$. For each fixed odd $r\ge15$, only finitely many $j_\alpha$ can give $1+1/r$.
\end{enumerate}
\end{theorem}

There is a simple family with just two possible exponents. If $u,v>1$ are distinct squarefree integers, then $\sqrt u+\sqrt v$ has exponent $1$ unless one of $u,v$ is twice the other, in which case the exponent is $6/5$ (Corollary~\ref{cor:two-roots}). For a single radical we obtain the following values.

\begin{corollary}\label{cor:radicals-intro}
If $D\in\Q_{>0}$ and $X^m-D$ is irreducible over $\Q$ with $m\ge2$, then
\[
 \muthin(D^{1/m})=
 \begin{cases}
  2 & m=2,\\
  3/2 & m=3,\\
  6/5 & m=4,\\
  1 & m\ge5.
 \end{cases}
\]
\end{corollary}

For a quantitative version, let $H_P(\alpha)$ denote the largest absolute coefficient of the primitive integral minimal polynomial, with positive leading coefficient. There are $\asymp B^5$ real quartic irrationals with $H_P(\alpha)\le B$.

\begin{theorem}\label{thm:density}
For every fixed $\varepsilon>0$,
\[
 \#\{\alpha\in\R:[\Q(\alpha):\Q]=4,\ H_P(\alpha)\le B,\
             \muthin(\alpha)>1+\varepsilon\}\ll_\varepsilon B^{7/2}.
\]
\end{theorem}
Thus the exponent tends to $1$ in density. The dependence on $\varepsilon$ leaves open the density of quartics with exponent exactly $1$.

\subsection{Counting in shrinking intervals}
The approximation exponent describes the smallest scales at which a thin set can approach $\alpha$. To compare different covers at larger scales we count
\[
 N_M(B,\kappa)=\#\{t\in M:H(t)\le B,\ |t-\alpha|<B^{-\kappa}\}.
\]
The radius here is the same for all the fractions counted. In degree three, three different maps give the largest counts as the radius decreases.

\begin{theorem}\label{thm:cubic-count}
Let $\alpha$ be a real cubic irrational and $0<\kappa<3/2$. For every thin set $M$,
\[
 N_M(B,\kappa)\ll_{\alpha,M,\kappa} B^{D_\alpha(\kappa)},\qquad
 D_\alpha(\kappa)=\max\left\{1-\kappa,\ \frac23-\frac\kappa2,\
                      \frac12-\frac\kappa3\right\}.
\]
A single thin set depending only on $\alpha$ attains the matching lower bound for every such $\kappa$.
\end{theorem}

The three terms come from a translated square, Newton's map for the minimal polynomial, and a degree-four map of McMullen. The changes occur at $\kappa=2/3$ and $\kappa=1$. Theorem~\ref{thm:counts} gives the bounds in all degrees. For the full image of a cover we obtain an asymptotic formula. More generally, for a finite Galois extension of $\Q(T)$ we count the parameters for which the specialization group is conjugate to a given subgroup. Whenever the associated exponent is positive the formula has a positive leading constant and a power saving (Theorem~\ref{thm:groups}).

\subsection{Specialization along continued fractions}
For an irreducible polynomial $F(T,X)\in\Q(T)[X]$ the \emph{generic Galois group} is the Galois group of its splitting field over $\Q(T)$ acting on the roots. The rational parameters where this group drops form a thin set. The gap below $2$ in Theorem~\ref{thm:degree-profile} therefore has the following consequence.

\begin{theorem}\label{thm:hilbert-intro}
Let $\alpha$ be a real algebraic number of degree at least three. For each irreducible $F(T,X)\in\Q(T)[X]$ of positive degree in $X$, there exists $N$ such that, for every $n\ge N$, the specialization $F(t_n,X)$ is defined, separable of the same degree, irreducible over $\Q$, and has the generic Galois group as a permutation group. Among real algebraic irrationals this property characterizes those of degree at least three.
\end{theorem}

The integer $N$ may depend on $\alpha$ and $F$. In particular, if $D$ is a positive integer and $[\Q(D^{1/m}):\Q]\ge3$, then the convergents of $D^{1/m}$ form a universal Hilbert set. This concerns the rational approximants and gives no bound on the partial quotients of $D^{1/m}$. Our general proof gives no numerical cutoff. For a quartic polynomial associated with $\sqrt[3]{2}$ we determine all four exceptional indices in Appendix~\ref{app:effective}.

For a quadratic irrational the entire set of convergents is thin. Even in this case one can obtain simultaneous specialization for suitable families. For example, fix $g\ge2$ and a block length $L$. For every sufficiently late block of $L$ consecutive convergents of $\sqrt2$, the splitting fields of $X^{2g+1}-X-t_n$ in the block are jointly linearly disjoint and each has group $S_{2g+1}$. Zarhin's theorems then determine the geometric endomorphism ring of the product of the corresponding Jacobians (Theorem~\ref{thm:blocks}).

\subsection{Relation to earlier work}
McKinnon and Roth \cite{MR} describe approximation on curves in terms of the branches of the normalization. Our local calculation combines Roth's theorem with the height of a morphism. The optimization over covers uses the full Galois orbit of the point above $\alpha$. The sharp cubic example uses McMullen's construction \cite[Proposition~1.2(ii)]{McMullen}.

For quartics we use the irreducibility and enumeration of pure-cycle covers due to Liu and Osserman \cite{LO}. The degree-three case is related to the elliptic description of covers with four critical values \cite{Bogatyrev,Pakovich}. Its arithmetic criterion also follows from Duke's theorem on discriminants of pencils of binary cubics \cite[Theorem~4]{Duke}, by allowing scalar multiples of the branch quartic. We explain the twisting argument and give a geometric proof over $\Q$. In higher degrees we study the two cross-ratios of the ramification and branch points. An integral determinant relating them supplies an obstruction valid in every degree. The quotient by changes of ordering yields curves over the $j$-line whose rational points govern the possible exponents.

Global bounds for thin sets are surveyed in \cite{BPW}. For projective space see in particular \cite{BCSSV}. We study a shrinking neighborhood of one algebraic point. Local distribution without the thin-set restriction is studied in much greater generality by Huang and de Saxc\'e \cite{HdS}. For specialization groups, compare the bounds for integral parameters of Castillo and Dietmann \cite{CD} and the use of intermediate covers in \cite{Muller,KS}. We keep the target and the cover fixed and obtain the leading term separately for each conjugacy class of subgroups with a growing count.

Prescribed universal Hilbert sets have been studied in \cite{Bilu,DZ,CZ,FW}. D\`ebes and Zannier \cite[Theorem~2]{DZG} use a local height inequality and allow a choice among finitely many homographies. Here the parameter is prescribed. Bugeaud and Nguyen \cite[Theorem~1.1]{BN} study recurrence restrictions on the denominators of convergents. Our question instead imposes an algebraic condition on the reduced rational value.

The proofs of the degree bounds occupy Sections~\ref{sec:fixed} and~\ref{sec:quartic}. Sections~\ref{sec:cross}--\ref{sec:density} treat the arithmetic of quartics. Readers interested primarily in counting and specialization can pass directly from the degree bounds to Sections~\ref{sec:count}--\ref{sec:hilbert}.

\section{Preliminaries}\label{sec:prelim}

All curves are smooth, projective, and geometrically integral over $\Q$ unless stated otherwise. We fix an embedding $\Qbar\hookrightarrow\C$. A real algebraic point means a geometric point with algebraic coordinates fixed by complex conjugation. The degree of a nonconstant map of curves is the degree of the induced extension of function fields. All such extensions are separable in characteristic zero. Constants in $O(1)$, $\ll$, and $\asymp$ may depend on the fixed algebraic number, curve, or map, but not on a varying rational point.

\subsection{Heights, approximation exponents, and continued fractions}
For $[p:q]\in\PP^1(\Q)$ represented by coprime integers, set
\[
H([p:q])=\max\{|p|,|q|\},\qquad h=\log H.
\]
This is independent of the choice of primitive representative. On the affine line we take $q>0$. Along a sequence $p/q\to\alpha\in\R$, one has $H(p/q)\asymp_\alpha q$.

For a morphism $f:\PP^1\to\PP^1$ of degree $r$, height functoriality gives
\begin{equation}\label{eq:height-prelim}
 h(f(t))=r h(t)+O_f(1),\qquad t\in\PP^1(\Q).
\end{equation}
See \cite[Chapter~IV, Lemma~4.1]{Milne}. General Weil heights and their functoriality are treated in \cite[Chapters~1--2]{BG}. In particular, \eqref{eq:height-prelim} concerns the height of the \emph{reduced} output and already includes possible cancellation of numerator and denominator.

We use $\mu_M$ and $\muthin$ as defined in the introduction. For a subset of $\PP^1(\Q)$ we omit infinity when computing its approximation exponent. Multiplying the approximation inequality or the height by a fixed positive constant does not change its exponent. This follows by comparing with exponents differing by an arbitrary positive $\varepsilon$. The defining inequality need not hold infinitely often at the supremum.

\begin{theorem}[Roth \cite{Roth}]\label{thm:roth-prelim}
For a real algebraic irrational $\beta$ and every $\varepsilon>0$, the inequality
\[
0<|\beta-t|<H(t)^{-2-\varepsilon}
\]
has only finitely many rational solutions.
\end{theorem}

We use simple continued fractions throughout. Thus $\beta=[a_0;a_1,a_2,\ldots]$, with $a_0\in\Z$ and $a_j\ge1$ for $j\ge1$. The $n$-th convergent is $p_n/q_n=[a_0;\ldots,a_n]$, in lowest terms with $q_n>0$. We index from $n=0$, so $p_0/q_0=a_0/1$, and put $q_{-1}=0$. The denominators tend to infinity. The complete quotient $\beta_{n+1}=[a_{n+1};a_{n+2},\ldots]$ is the infinite tail, and
\begin{equation}\label{eq:cf-prelim}
 \left|\beta-\frac{p_n}{q_n}\right|
 =\frac1{q_n^2(\beta_{n+1}+q_{n-1}/q_n)}<\frac1{q_n^2}.
\end{equation}
This follows by substituting the tail into the fractional-linear expression for $\beta$ and using $|p_nq_{n-1}-p_{n-1}q_n|=1$ \cite{HardyWright}. Together with Roth, \eqref{eq:cf-prelim} gives
\[
 \left|\beta-\frac{p_n}{q_n}\right|=H(p_n/q_n)^{-2+o(1)}
\]
for algebraic $\beta$. No information about the distribution of the partial quotients is used.

\subsection{Ramification and local distance}
If $f:C\to D$ is a nonconstant map and $P\in C(\Qbar)$, its \emph{local degree} $e_P(f)$ is the order of vanishing at $P$ of the pullback of a uniformizer at $f(P)$. A point with $e_P(f)>1$ is a ramification point, or critical point. Its image is a branch value. Local degrees multiply under composition. Over $\C$, the local expansion is a nonzero unit times a power of a local coordinate. Thus, for real points near a real $P$,
\begin{equation*}
 \dist(f(Q),f(P))\asymp\dist(Q,P)^{e_P(f)}.
\end{equation*}
Any smooth local distance can be used. Two such choices are comparable near the fixed point.

For a degree-$r$ map of curves, Riemann--Hurwitz reads
\begin{equation*}
 2g(C)-2=r(2g(D)-2)+\sum_{P\in C(\Qbar)}(e_P(f)-1).
\end{equation*}
See \cite[Tag~0C1B]{Stacks}. For a self-map of $\PP^1$, the sum is $2r-2$. If the map is defined over $\Q$, Galois conjugation preserves all local degrees. We will apply this observation to the entire orbit of a ramification point.

For a connected cover of the complex projective line, the \emph{geometric monodromy group} acts transitively on a general fiber. A small loop around a branch value gives a permutation whose cycle lengths are the local degrees in that fiber. A \emph{pure-cycle cover} has exactly one ramified point over each branch value. We use this terminology from Liu--Osserman \cite[\S2]{LO}. Their monodromy theorem, quoted later, determines the groups arising in our quartic situation. Recall also that primitivity is equivalent to the absence of a nontrivial intermediate cover. For a rational map, it rules out a nontrivial decomposition.

\subsection{Thin sets and exceptional Hilbert specializations}\label{subsec:thin}
\begin{definition}\label{def:thin}
A subset $M\subseteq\PP^1(\Q)$ is \emph{thin} if
\[
 M\subseteq M_0\cup\bigcup_{i=1}^s\pi_i(C_i(\Q)),
\]
where $M_0$ is finite and each $\pi_i:C_i\to\PP^1$ has degree at least two. All curves, maps, and the finite union are fixed.
\end{definition}
This is the standard definition on the line after normalization and projective completion. See \cite[Chapter~9]{SerreMW} and \cite[\S1.2]{BPW}. We may restrict to geometrically integral smooth projective sources. Normalization changes the rational image by at most finitely many points, while a normal connected curve with a larger constant field has no rational point. A genus-zero source with a rational point is $\PP^1$ over $\Q$.

Two simple properties will be useful. If a finite union supplies infinitely many approximants of a given quality, at least one of its members must do so. Hence
\[
 \mu_{M_1\cup\cdots\cup M_s}(\alpha)=\max_i\mu_{M_i}(\alpha).
\]
The exponent is also unchanged by a rational change of coordinate. Indeed, a M\"obius transformation $\gamma\in\PGL_2(\Q)$ preserves thin sets and changes heights only by a bounded factor. Its pole is rational, so $\gamma$ is regular at $\alpha$ and has nonzero derivative there. Distances to the target are therefore changed only by bounded factors as well, giving
\[
 \muthin(\gamma(\alpha))=\muthin(\alpha).
\]

Let $F(T,X)\in\Q(T)[X]$ be separable and irreducible, and let $L$ be its splitting field over $\Q(T)$. The parameter $T$ remains indeterminate. The \emph{generic Galois group} is
\[
 G_{\mathrm{gen}}=\Gal(L/\Q(T)),
\]
with its natural permutation action on the roots of $F$.

For a rational parameter $t$ at which the specialization is defined, separable, and of the same degree, let $L_t$ be the splitting field of $F(t,X)$ over $\Q$. We write $G_t=\Gal(L_t/\Q)$. To say that specialization preserves the generic group means that $G_t$ and $G_{\mathrm{gen}}$ are isomorphic in their permutation actions on the roots.

For example, $X^2-T$ has generic group of order two. The specialization $t=2$ retains this group, whereas every nonzero rational square gives the trivial group. There are therefore infinitely many exceptional rational parameters. Theorem~\ref{thm:hilbert-intro} asserts finiteness only along the prescribed convergents.

The group $G_{\mathrm{gen}}$ is also called the \emph{arithmetic} Galois group. After extending the base field to $\Qbar(T)$, the splitting field gives the \emph{geometric} Galois group, which may be smaller. For a finite Galois extension of $\Q(T)$, \emph{regularity} means that $\Q$ is algebraically closed in the extension. Equivalently, the arithmetic and geometric groups coincide.

\begin{theorem}[Hilbert irreducibility]\label{thm:hilbert-prelim}
Let $F(T,X)\in\Q(T)[X]$ be irreducible and of positive degree in $X$. There is a thin set $M_F\subseteq\PP^1(\Q)$ such that every $t\notin M_F$ gives a defined, separable specialization $F(t,X)$ of the same degree, irreducible over $\Q$, with the generic Galois group in its permutation representation.
\end{theorem}
See \cite[Chapter~9]{SerreMW} or \cite[\S1.1]{BPW}. For completeness, here is the exceptional-set construction. Remove infinity, poles, degree drops, zeros of the discriminant and branch values of the normalized splitting cover. Outside these finitely many points the specialized roots are distinct and the specialized group identifies, up to conjugacy, with the decomposition group in its action on the roots. If the specialized Galois group is proper, it lies in a conjugate of one of the finitely many maximal proper subgroups of $G_{\mathrm{gen}}$. The corresponding quotient of the normalized splitting cover has degree at least two and acquires a rational point above $t$. The images of these quotient covers, together with the finitely many removed parameters, form $M_F$. This argument does not require the generic extension to be regular.

\subsection{Elliptic curves, isogenies, and heights}
An elliptic curve is a smooth projective genus-one curve with a specified rational point $O$. Its group law identifies a point $P$ with the degree-zero divisor class $[P-O]$ in $\Pic^0(E)$. A nonconstant origin-preserving morphism is an \emph{isogeny}. In characteristic zero it is unramified, and its degree is the order of its geometric kernel. A finite Galois-stable subgroup defines a quotient isogeny over $\Q$. If $\phi:E\to E'$ has degree $n$, its dual satisfies
\begin{equation*}
 \widehat\phi\phi=[n],\qquad\phi\widehat\phi=[n].
\end{equation*}
These facts, and the correspondence between nonconstant maps of genus-one curves and isogenies after choices of origins, are standard. See \cite[Chapter~III, \S\S4--6]{Silverman}. If a genus-one curve $C$ has no rational point, its Jacobian $\Pic^0(C)$ still exists over $\Q$. A map $C\to E$ induces pullback $\Pic^0(E)\to\Pic^0(C)$ without choosing an origin on $C$.

We will use the following elementary order-three criterion. On a short Weierstrass model
\[
 E:\quad v^2=u^3+A u+B,
\]
the nonzero points of order three have $u$-coordinates satisfying
\begin{equation}\label{eq:division-three}
 \psi_3(u)=3u^4+6Au^2+12Bu-A^2=0.
\end{equation}
This is the usual order-three division polynomial. One may obtain it from the duplication formula by imposing $u([2]P)=u(P)$. A root of $\psi_3$ is not a root of the cubic on the right-hand side of the Weierstrass equation, since otherwise the curve would be singular. Hence every root is the common $u$-coordinate of a pair $\{P,-P\}$ of nonzero points of order three. It follows that $E$ admits a $3$-isogeny over $\Q$ exactly when $\psi_3$ has a rational root. Indeed, rationality of the common $u$-coordinate is equivalent to Galois stability of $\{O,P,-P\}$. The individual points $P$ and $-P$ need not be rational.

We normalize the canonical height by
\begin{equation}\label{eq:canonical-prelim}
 h(u(P))=2\hhat(P)+O_E(1),\qquad
 \hhat([n]P)=n^2\hhat(P).
\end{equation}
The Mordell--Weil theorem makes $E(\Q)$ finitely generated. The canonical height is a positive-definite quadratic form modulo torsion, so for fixed $R$,
\[
 \hhat([n]Q+R)=n^2\hhat(Q)+O_{n,R}(\sqrt{\hhat(Q)})+O_{n,R}(1).
\]
For a degree-$d$ map $\pi:E\to\PP^1$, the height pairing also gives
\begin{equation*}
 h(\pi(P))=d\hhat(P)+O_\pi(\sqrt{\hhat(P)})+O_\pi(1).
\end{equation*}
For example, subtract $d[O]$ from $\pi^*\mathcal O(1)$ and use the bilinear pairing for the resulting degree-zero class. See \cite[Chapter~IV, \S\S4 and 6]{Milne}. That reference's canonical height is twice the normalization in \eqref{eq:canonical-prelim}.

\subsection{Approximation on curves of positive genus}
The following standard consequence of Roth and height amplification is recalled with proof. It is also part of the classical approximation theory summarized in \cite{MR}.

\begin{lemma}\label{lem:elliptic}
Let $E/\Q$ be an elliptic curve and let $B\in E(\Qbar)\cap E(\R)$. For every $\epsilon>0$, only finitely many $P\in E(\Q)\setminus\{B\}$ satisfy
\begin{equation}\label{eq:ellapprox}
\dist(P,B)<\exp(-\epsilon\hhat(P)),
\end{equation}
where the canonical height is normalized by $h(x(P))=2\hhat(P)+O(1)$.
\end{lemma}

\begin{proof}
Suppose that distinct points $P_j$ satisfy \eqref{eq:ellapprox}. After passing to a subsequence, $\hhat(P_j)\to\infty$. Choose an integer $m$ with $\epsilon m^2>4$. Since $E(\Q)/mE(\Q)$ is finite, a further subsequence has the form
\[
 P_j=[m]Q_j+R
\]
with $R\in E(\Q)$ fixed. The height pairing gives
\[
 \hhat(P_j)=m^2\hhat(Q_j)+O(\sqrt{\hhat(Q_j)})+O(1),
\]
so $\hhat(Q_j)\to\infty$.

By compactness of $E(\R)$, we may assume $Q_j\to B'$ with $[m]B'+R=B$. The point $B'$ is algebraic. Since multiplication by $m$ is unramified, local distances before and after this map are comparable. Hence
\[
 -\log\dist(Q_j,B')\ge(\epsilon m^2-o(1))\hhat(Q_j).
\]
Choose a rational M\"obius transform $z$ of the Weierstrass coordinate $u$ which is regular at $B'$, and put $\xi=z(B')$. Then
\[
 h(z(Q_j))=2\hhat(Q_j)+O(1),\qquad
 |z(Q_j)-\xi|\ll\dist(Q_j,B').
\]
The map $z:E\to\PP^1$ has finite fibers. Discarding the finitely many points with value $\xi$ and passing to a subsequence, we obtain distinct rational approximations to $\xi$ with exponent greater than $2$. This contradicts Roth if $\xi\notin\Q$, and the elementary rational-denominator bound if $\xi\in\Q$.
\end{proof}

\begin{proposition}\label{prop:positive-genus}
Let $C/\Q$ be a smooth projective geometrically integral curve of positive genus and $\pi:C\to\PP^1$ a nonconstant morphism. For every real algebraic $\alpha$ and every $\epsilon>0$, only finitely many distinct $r\in\pi(C(\Q))\cap\Q$ satisfy
\[
0<|r-\alpha|<H(r)^{-\epsilon}.
\]
\end{proposition}

\begin{proof}
If $g(C)\ge2$, Faltings' theorem makes $C(\Q)$ finite \cite{Faltings}. If $g(C)=1$ and $C(\Q)$ is empty, there is nothing to prove. Otherwise choose a rational point as origin and write $C=E$.

Suppose an infinite sequence of outputs satisfies the stated inequality. After passage to a subsequence, their preimages $P_j$ tend to an algebraic real point $B$ with $\pi(B)=\alpha$, and $\hhat(P_j)\to\infty$. Put $e=e_B(\pi)$ and $d=\deg\pi$. The local expansion and the height comparison recalled above give
\[
 -\log\dist(P_j,B)
 \ge \frac{\epsilon}{e}h(\pi(P_j))-O(1)
 =\left(\frac{\epsilon d}{e}+o(1)\right)\hhat(P_j).
\]
This contradicts Lemma~\ref{lem:elliptic}, applied with any positive constant smaller than $\epsilon d/e$.
\end{proof}

\section{Approximation through a rational map}\label{sec:fixed}
We begin with the standard local-height calculation in a form that also records sharpness.

\begin{proposition}\label{prop:local-exact}
Let $f\in\Q(t)$ have degree $r\ge2$, and let $\alpha$ be a real algebraic irrational. If $f^{-1}(\alpha)$ contains a real point, then
\begin{equation}\label{eq:local-exact}
\mu_{f(\PP^1(\Q))\cap\Q}(\alpha)
=\max_{\beta\in f^{-1}(\alpha)\cap\R}\frac{2e_\beta(f)}r,
\end{equation}
where $e_\beta(f)$ is the local degree. If there is no real preimage, the exponent is zero.
\end{proposition}

\begin{proof}
If the real fiber is empty, compactness gives a real neighborhood of $\alpha$ disjoint from $f(\PP^1(\R))$, and the exponent is zero. Assume otherwise. Every preimage of $\alpha$ is algebraic and irrational, and none is the point at infinity, since $f$ maps rational points to rational points. At a real preimage $\beta$, with $e=e_\beta(f)$, the local expansion and \eqref{eq:height-prelim} give
\begin{equation}\label{eq:localheight}
 |f(u)-\alpha|\asymp|u-\beta|^e,
 \qquad H(f(u))\asymp H(u)^r.
\end{equation}
In particular, the second comparison already accounts for reduction of the output fraction.

Let $v$ exceed the right side of \eqref{eq:local-exact}. If infinitely many distinct outputs $t_j=f(u_j)$ satisfied $|t_j-\alpha|<H(t_j)^{-v}$, compactness of $\PP^1(\R)$ would give a subsequence $u_j\to\beta\in f^{-1}(\alpha)\cap\R$. Equation~\eqref{eq:localheight} would then imply
\[
 |u_j-\beta|\ll H(u_j)^{-rv/e_\beta(f)}.
\]
Since $rv/e_\beta(f)>2$, this contradicts Roth.

For the reverse inequality, take the convergents $u_j$ of a real preimage $\beta$. The convergent inequality and \eqref{eq:localheight} give
\[
 |f(u_j)-\alpha|\ll H(u_j)^{-2e_\beta(f)}
 \ll H(f(u_j))^{-2e_\beta(f)/r}.
\]
There are infinitely many distinct outputs because $f$ has finite fibers. Fixed multiplicative constants do not affect the exponent, so this proves the lower bound.
\end{proof}

\begin{lemma}\label{lem:ramification}
Suppose $[\Q(\alpha):\Q]=m\ge3$, $f\in\Q(t)$ has degree $r\ge2$, and $f(\beta)=\alpha$. Put $e=e_\beta(f)$. Then
\begin{equation}\label{eq:RH}
[\Q(\beta):\Q](e-1)\le2r-2,\qquad m(e-1)\le2r-2.
\end{equation}
Consequently
\begin{equation}\label{eq:degree-bound}
\frac{2e}{r}\le
\begin{cases}
3/2,&m=3,\\
4/3,&m=4,\\
1,&m\ge5.
\end{cases}
\end{equation}
If $2e>r$, then $[\Q(\beta):\Q]\le4$. For $m=3$, equality at $3/2$ requires $(r,e)=(4,3)$. For $m=4$, the inequality $2e>r$ forces $[\Q(\beta):\Q]=4$ and $r=2e-1$. The largest ratio is $4/3$, attained only for $(r,e)=(3,2)$, and all other ratios are at most $6/5$.
\end{lemma}

\begin{proof}
Put $n=[\Q(\beta):\Q]$. The inclusion $\Q(\alpha)\subseteq\Q(\beta)$ gives $m\mid n$, and the $n$ conjugates of $\beta$ all have local degree $e$. Riemann--Hurwitz therefore gives \eqref{eq:RH}.

When $2e\le r$, the ratio in \eqref{eq:degree-bound} is at most $1$. Otherwise $e\ge2$ and $r\le2e-1$, so
\[
 n(e-1)\le2r-2\le4(e-1).
\]
Thus $n\le4$, which rules out $m\ge5$. If $m=4$, then $n=4$ and equality holds throughout. Hence $r=2e-1$ is odd and
\[
 \frac{2e}{r}=1+\frac1r.
\]
This is $4/3$ for $r=3$, and at most $6/5$ for $r\ge5$.

For $m=3$, the bound $3(e-1)\le2r-2$ gives $e\le1,2$ when $r=2,3$, respectively. For $r\ge4$ it gives
\[
 \frac{2e}{r}\le\frac43+\frac{2}{3r}\le\frac32,
\]
with equality only for $r=4$ and $e=3$.
\end{proof}

\begin{corollary}\label{cor:thin-upper}
For every real algebraic irrational $\alpha$,
\[
 \muthin(\alpha)
 =\sup_{\substack{f\in\Q(t)\\\deg f\ge2}}
   \mu_{f(\PP^1(\Q))}(\alpha).
\]
If $[\Q(\alpha):\Q]\ge3$, every thin set satisfies the corresponding upper bound in \eqref{eq:degree-bound}.
\end{corollary}
\begin{proof}
In a finite union some constituent must supply infinitely many of the approximants. Finite sets contribute no positive exponent, and neither do positive-genus covers, by Proposition~\ref{prop:positive-genus}. A genus-zero curve either has no rational points or is isomorphic to $\PP^1$ over $\Q$. Thus rational maps suffice to compute the supremum. Their images are thin, and Proposition~\ref{prop:local-exact} and Lemma~\ref{lem:ramification} give the upper bounds.
\end{proof}

\subsection{A general lower bound}\label{sec:sharpness}
For every real algebraic irrational $\alpha$, choose $a\in\Q$ with $a<\alpha$ and set $f(t)=t^2+a$. A real preimage $\sqrt{\alpha-a}$ is irrational and unramified. Proposition~\ref{prop:local-exact} therefore gives
\begin{equation}\label{eq:lower-one}
\muthin(\alpha)\ge1.
\end{equation}
Together with Corollary~\ref{cor:thin-upper}, this proves the exact value $1$ in all degrees at least five.

\subsection{Quadratic irrationals}
Let $A x^2+B x+C$ be an integral minimal polynomial of a quadratic irrational $\alpha$. For its convergents define
\[
k_n=A p_n^2+B p_nq_n+Cq_n^2.
\]
Let $\alpha'$ be the other root. Then
\[
 k_n=Aq_n^2(p_n/q_n-\alpha)(p_n/q_n-\alpha'),
\]
so the convergent inequality shows that the nonzero integers $k_n$ are bounded. For each possible value $k\ne0$, the smooth projective conic associated with
\begin{equation}\label{eq:quadratic-conic}
kY^2=A X^2+B X+C
\end{equation}
maps to the $X$-line with degree two, and the convergent lifts to $(p_n/q_n,1/q_n)$. Thus the entire set of convergents is contained in a fixed thin set. Roth and the convergent inequality give
\begin{equation*}
\muthin(\alpha)=2.
\end{equation*}

\subsection{Cubic irrationals and McMullen's map}
We use a root-finding map of McMullen \cite[Proposition~1.2, p.~471]{McMullen}. For an irreducible depressed cubic
\[
P(t)=t^3+a t+b,\qquad \Delta=-4a^3-27b^2\ne0,
\]
put
\begin{align*}
B(t)&=3a t^4+18b t^3-6a^2t^2-6ab t-a^3-9b^2,\\
A(t)&=tB(t)-P(t)(3a t^2+9b t-a^2),\\
F_P(t)&=\frac{A(t)}{B(t)}.
\end{align*}
The exact identities
\begin{equation*}
A'B-AB'=-6\Delta P^2,
\qquad \Res_t(P,B)=\Delta^3
\end{equation*}
record the needed features. The coefficient of $t^4$ in $A$ is $9b\ne0$, since the depressed cubic is irreducible. Thus $A$ has degree four. A common finite zero of $A$ and $B$ would, by the first identity, be a root of $P$, contradicting the second identity. There is no common point at infinity in the degree-four homogenizations. Hence $F_P$ has degree four.

At each root $\alpha$ of $P$, the denominator is nonzero, $F_P(\alpha)=\alpha$, and the derivative has a zero of order exactly two. The local degree there is therefore three. Proposition~\ref{prop:local-exact} gives
\[
\mu_{F_P(\PP^1(\Q))}(\alpha)=\frac32.
\]
A rational translation depresses an arbitrary monic cubic, and conjugating the map by that translation preserves its degree and the relevant local degrees. This proves $\muthin(\alpha)=3/2$ for every real cubic irrational. For $\alpha=\sqrt[3]{2}$, McMullen's map specializes to
\[
F_P(t)=\frac{t(t^3+4)}{2(t^3+1)}.
\]
This settles Theorem~\ref{thm:degree-profile} outside degree four. In the quadratic case any conic containing infinitely many convergents gives a single rational map attaining the supremum.

\section{Quartic exponents and covers with four branch values}\label{sec:quartic}

\subsection{The least degree of a cover}
For a quartic irrational $\alpha$, let $r_\alpha$ be the least odd integer $r\ge3$ for which there is a degree-$r$ map $f:\PP^1\to\PP^1$ over $\Q$ whose branch values are the four conjugates of $\alpha$, with ramification partition
\begin{equation}\label{eq:pure-partition}
 \left(\frac{r+1}{2},\underbrace{1,\ldots,1}_{(r-1)/2}\right)
\end{equation}
over each of them. Set $r_\alpha=\infty$ if no such map exists. A cover with one ramification point in each branch fiber is called a \emph{pure-cycle cover} \cite{LO}. Here all four ramification indices are equal.

\begin{theorem}\label{thm:quartic-spectrum}
For every real quartic irrational,
\begin{equation}\label{eq:quartic-spectrum}
 \muthin(\alpha)=
 \begin{cases}
 1+1/r_\alpha,&r_\alpha<\infty,\\
 1,&r_\alpha=\infty.
 \end{cases}
\end{equation}
The supremum is attained by the image of one rational map. Moreover, any rational map $f$ of degree at least two with $\mu_{f(\PP^1(\Q))}(\alpha)>1$ has the form prescribed in \eqref{eq:pure-partition}. Its critical point $\beta$ over $\alpha$ satisfies $\Q(\beta)=\Q(\alpha)$.
\end{theorem}

\begin{proof}
By Corollary~\ref{cor:thin-upper}, it is enough to consider rational maps. Suppose that $f$ has degree $r$ and its image has exponent greater than $1$. Proposition~\ref{prop:local-exact} gives a real preimage $\beta$ with local degree $e>r/2$. Lemma~\ref{lem:ramification} then gives
\[
 [\Q(\beta):\Q]=4,\qquad r=2e-1.
\]
The four conjugates of $\beta$ contribute $4(e-1)=2r-2$, so they exhaust the ramification. The field inclusion $\Q(\alpha)\subseteq\Q(\beta)$ is an equality, so their images are the four distinct conjugates of $\alpha$. All other points in these fibers are unramified. This is exactly \eqref{eq:pure-partition}, and its exponent is $2e/r=1+1/r$.

Conversely, in a cover of type \eqref{eq:pure-partition}, the unique ramification point above a real conjugate of $\alpha$ is fixed by complex conjugation and is therefore real. Proposition~\ref{prop:local-exact} gives exponent $1+1/r$. If such covers exist, their least degree gives the largest exponent. If none exists, \eqref{eq:lower-one} is sharp and is attained by the quadratic map used there. This proves \eqref{eq:quartic-spectrum} and attainment in both cases.
\end{proof}

The branch set is unchanged when $\alpha$ is replaced by a real conjugate, so the optimum is the same at all such conjugates. This completes the proof of Theorem~\ref{thm:degree-profile}.

\begin{corollary}\label{cor:finite-degree-test}
Fix $\tau>1$. For a quartic irrational, $\muthin(\alpha)>\tau$ if and only if a cover of type \eqref{eq:pure-partition} exists over $\Q$ for some odd
\[
 3\le r<\frac1{\tau-1}.
\]
In particular, for a fixed improvement above $1$ only finitely many degrees need be considered.
\end{corollary}

\begin{proposition}[Monodromy of the extremal covers]\label{prop:monodromy}
A map of degree $r$ as in \eqref{eq:pure-partition} has geometric monodromy group
\[
 \begin{cases}
 S_r,&r\equiv3\pmod4,\\
 A_r,&r\equiv1\pmod4.
 \end{cases}
\]
In particular it is indecomposable even over $\Qbar$.
\end{proposition}
\begin{proof}
Its four branch cycles are cycles of length $e=(r+1)/2$, with the remaining letters fixed. The genus-zero pure-cycle monodromy theorem of Liu--Osserman \cite[Theorem~5.3]{LO} applies. Its exceptional case has three branch points and is irrelevant here. The group is $S_r$ when $e$ is even and $A_r$ when $e$ is odd. These natural permutation actions are primitive, so the map is indecomposable even over $\Qbar$.
\end{proof}

Geometric irreducibility of the relevant Hurwitz spaces \cite[Theorem~1.2]{LO} does not settle existence over $\Q$ for a prescribed arithmetic branch divisor. The latter is the condition appearing in $r_\alpha$.

\subsection{Degree three and elliptic isogenies}
Let $P(x)=x^4+bx^3+cx^2+dx+e\in\Q[x]$ be irreducible, and let $E$ denote the \emph{smooth projective model} of $y^2=P(x)$. In the chart $t=1/x$, $w=y/x^2$, its equation is
\[
 w^2=1+bt+ct^2+dt^3+et^4.
\]
There are two smooth rational points at infinity, given by $(t,w)=(0,\pm1)$, and the map $x:E\to\PP^1$ is unramified there. Its four ramification points lie over the distinct roots of $P$. Riemann--Hurwitz therefore gives $2g(E)-2=-4+4=0$. The ordinary plane quartic closure is singular at infinity.

Write $O=\infty_+$ and $U=\infty_-$, and choose $O$ as the origin. Since the fibers of $x$ are linearly equivalent to $O+U$, its involution is
\begin{equation*}
\iota(R)=U-R.
\end{equation*}
The translation by $U$ reflects the choice of quartic coordinates. Over $\C$, the following construction is the degree-three case of the elliptic description of rational maps with four critical values. See \cite[Theorem~1]{Bogatyrev}. We include both directions over $\Q$, keeping track of the quotient and its rational point.

\begin{proposition}\label{prop:cover-isogeny}
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item There is a degree-three morphism $f:\PP^1\to\PP^1$ over $\Q$ whose branch values are exactly the four roots of $P$, with ramification partition $(2,1)$ over each root.
\item The elliptic curve $E$ admits a degree-three isogeny defined over $\Q$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of \textup{(i)}$\Rightarrow$\textup{(ii)}]
Let $X$ be the normalization of the fiber product of $f:\PP^1_s\to\PP^1_x$ and $E\to\PP^1_x$. Over $\Qbar$, the quadratic function-field extension defining $E$ cannot be contained in the degree-three extension defining $f$. Their compositum therefore has degree six, and $X$ is geometrically integral.

The double cover $X\to\PP^1_s$ is branched where $P(f(s))$ has odd order. Over each root of $P$, the point of local degree one contributes a branch point and the point of local degree two does not. Poles of $f$ have even order in $P(f(s))$. Thus there are four branch points, and Riemann--Hurwitz gives $g(X)=1$.

The projection $X\to E$ has degree three. Pullback gives a morphism over $\Q$,
\[
 E\simeq\Pic^0(E)\longrightarrow\Pic^0(X).
\]
After choosing an origin on $X_{\Qbar}$, it is the dual of the degree-three isogeny underlying the projection, and hence is itself an isogeny of degree three. No rational origin on $X$ is needed to define this pullback.
\end{proof}

\begin{proof}[Proof of \textup{(ii)}$\Rightarrow$\textup{(i)}]
Let $\phi:E\to E'$ be a degree-three isogeny over $\Q$, with dual $\widehat\phi$. Define
\[
 \iota'(R)=\phi(U)-R,\qquad \Phi(R)=\widehat\phi(R)-U.
\]
The identity $\widehat\phi\phi=[3]$ gives
\[
 \Phi(\iota'(R))=2U-\widehat\phi(R)=\iota(\Phi(R)).
\]
Thus $\Phi$ descends to the quotients and gives a commutative diagram
\[
\begin{CD}
 E' @>{\Phi}>> E\\
 @V{q'}VV @VV{x}V\\
 C:=E'/\langle\iota'\rangle @>{f}>> \PP^1.
\end{CD}
\]
The involution $\iota'$ has four fixed points, given by $[2]R=\phi(U)$, so $C$ has genus zero. The image of the origin of $E'$ is rational, hence $C\simeq\PP^1$ over $\Q$. Since both vertical maps have degree two, $\deg f=3$.

Above each fixed point $B$ of $\iota$, the \emph{\'{e}tale} map $\Phi$ has a three-point fiber stable under $\iota'$. Each such fiber contains a fixed point. There are four fibers and only four fixed points of $\iota'$, so each fiber consists of one fixed point and one exchanged pair. Comparing local degrees in the diagram gives
\[
 e_{q'(R)}(f)=\frac{e_{\Phi(R)}(x)}{e_R(q')}.
\]
The fixed point therefore gives local degree one on $C$, and the exchanged pair gives local degree two. Away from the four branch values of $x$, the map $f$ is unramified. Its branch partitions are consequently $(2,1)$, as required.
\end{proof}

\begin{proof}[Proof of the isogeny criterion in Theorem~\ref{thm:quartic-main}]
By Theorem~\ref{thm:quartic-spectrum}, the inequality $\muthin(\alpha)>6/5$ holds exactly when $r_\alpha=3$, and the value is then $4/3$. For degree three, the required ramification partition is $(2,1)$ over each conjugate of $\alpha$. Proposition~\ref{prop:cover-isogeny} identifies existence of this cover over $\Q$ with a $\Q$-defined $3$-isogeny on $E_\alpha$. This proves the equivalences and the remaining bound.
\end{proof}

\begin{remark}[Duke's discriminant criterion]\label{rem:duke}
Proposition~\ref{prop:cover-isogeny} also follows from Duke \cite[Theorem~4]{Duke}. We spell out the relation because prescribing a branch divisor leaves a scalar free. Homogenize $P$ to a binary quartic $P_h$. For a map $[A:B]$ defined by binary cubics, the branch divisor is cut out by $\disc_{u,v}(tA-sB)$. Conversely, if this discriminant is $cP_h(s,t)$ for $c\in\Q^\times$, the cubics have no common factor. A common linear factor over $\Qbar$ would contribute a squared resultant, contradicting squarefreeness. Thus the required map exists exactly when some scalar multiple of $P_h$ is a discriminant of a cubic pencil. This description absorbs the fixed scalar in the discriminant convention.

For a specified quartic $G$, Duke characterizes this representation by a rational point of order three on $Y^2=X^3-4I_D(G)X-16J_D(G)$, with his invariants $I_D,J_D$. Denominators in Gaussian coordinates can be cleared by multiplying $G$ by a fourth power. In the notation of Proposition~\ref{prop:coefficient-test}, $I=12I_D(P_h)$ and $J=432J_D(P_h)$, so for $G=P_h$ this is precisely the model obtained there. Taking $G=cP_h$ twists the curve by $c$. Some quadratic twist has a rational point of order three exactly when $E[3]$ has a Galois-stable line, since the character on such a line takes values in $\mathbb F_3^\times=\{\pm1\}$. This gives the isogeny criterion. For the orbit interpretation of pairs of binary cubics see also Bhargava and Ho \cite[Theorem~2.3]{BH}.
\end{remark}

\subsection{A coefficient criterion for the largest exponent}
The $3$-isogeny condition can be read directly from the quartic polynomial.

\begin{proposition}\label{prop:coefficient-test}
Let $P(x)=x^4+bx^3+cx^2+dx+e$ be irreducible over $\Q$, and let $\alpha$ be a real root. Put
\[
 \begin{aligned}
 I&=c^2-3bd+12e,\\
 J&=72ce+9bcd-27d^2-27b^2e-2c^3.
\end{aligned}
\]
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item $\muthin(\alpha)=4/3$,
\item $Z^4-6IZ^2-4JZ-3I^2$ has a rational root.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $x=t-b/4$ to obtain
\[
 P(t-b/4)=t^4+p t^2+q t+s,
\]
where
\begin{align*}
 p&=c-3b^2/8,\\
 q&=d-bc/2+b^3/8,\\
 s&=e-bd/4+b^2c/16-3b^4/256.
\end{align*}
Direct substitution gives $I=p^2+12s$ and $J=72ps-27q^2-2p^3$. On $y^2=t^4+pt^2+qt+s$ put
\begin{equation*}
 U=2(y+t^2)+p,\qquad V=2tU+q.
\end{equation*}
The equation of the curve gives
\begin{equation*}
 V^2=U^3-2pU^2+(p^2-4s)U+q^2.
\end{equation*}
The inverse on $U\ne0$ is
\[
 t=\frac{V-q}{2U},\qquad y=\frac{U-p}{2}-t^2.
\]
These formulas identify the function fields. The projective cubic is nonsingular, since otherwise its normalization would have genus zero, contrary to the genus of the quartic model. The map therefore extends to an isomorphism of smooth projective curves and sends $\infty_+$ to the origin. Finally, setting $W=U-2p/3$ gives
\begin{equation*}
 V^2=W^3-\frac I3W-\frac J{27}.
\end{equation*}
Apply \eqref{eq:division-three} with $A=-I/3$, $B=-J/27$. Substitution $W=Z/3$ gives
\[
 27\psi_3(Z/3)=Z^4-6IZ^2-4JZ-3I^2.
\]
The rational-root characterization of a rational $3$-isogeny in the preliminaries, followed by Theorem~\ref{thm:quartic-main}, proves the assertion.
\end{proof}

Thus a rational-root test decides whether the largest exponent occurs. We will give a finite test for every fixed threshold greater than $1$ in Section~\ref{sec:hurwitz}.

\subsection{The two special invariants}
For the Weierstrass equation just obtained,
\[
 j_\alpha=1728\,\frac{4I^3}{4I^3-J^2}.
\]
In particular, the invariant vanishes when $I=0$. The coefficient test then has the root $Z=0$, so $\muthin(\alpha)=4/3$. An example is any real root of $X^4+6X^2-3$, which is Eisenstein at $3$.

We recall a useful observation about four marked points. For an ordered quadruple of distinct points, its \emph{cross-ratio} will mean the image of the fourth point under the unique projective transformation taking the first three to $0,1,\infty$, in that order. Reordering replaces the cross-ratio $y$ by one of its six transforms under $y\mapsto 1-y$ and $y\mapsto1/y$. The kernel of this action of $S_4$ is the Klein four group. The double cover branched at these points has, over $\Qbar$, a Legendre equation, so its invariant is
\begin{equation}\label{eq:jline}
 \mathcal J(y)=256\,\frac{(1-y+y^2)^3}{y^2(1-y)^2}.
\end{equation}
This degree-six function is the quotient by the six transformations. Thus two unordered quadruples are projectively equivalent over $\Qbar$ exactly when their invariants agree.

\begin{lemma}\label{lem:unique}
Fix four distinct source points $u_i$ and four distinct target points $v_i$. There is at most one map of degree $2e-1$ taking $u_i$ to $v_i$ with local degree $e$ for every $i$.
\end{lemma}
\begin{proof}
Write two such maps as pairs of homogeneous forms $[A:B]$ and $[C:D]$. The form $AD-BC$ vanishes to order at least $e$ at all four points. Its degree is $4e-2$, so it vanishes identically.
\end{proof}

\begin{proposition}\label{prop:harmonic}
If $j_\alpha=1728$, then $\muthin(\alpha)=6/5$.
\end{proposition}
\begin{proof}
Here $J=0$ and $I\ne0$. A rational root in Proposition~\ref{prop:coefficient-test} would give a rational solution $z=Z^2/I$ of $z^2-6z-3=0$, which is impossible. This gives the upper bound.

For $d\ne0$, Halley's iteration for $X^4-d$ is
\[
 H_d(t)=\frac{t(3t^4+5d)}{5t^4+3d},\qquad
 H_d'(t)=\frac{15(t^4-d)^2}{(5t^4+3d)^2}.
\]
It has degree five and fixes all four roots with local degree three. The fourth roots of unity have invariant $1728$. Conjugating $H_1$ by a projective transformation over $\Qbar$ gives a map fixing the four conjugates of $\alpha$ with these same local degrees. Every Galois conjugate of this map has the same property, so Lemma~\ref{lem:unique} shows that it is defined over $\Q$. Its exponent at $\alpha$ is $6/5$.
\end{proof}

For $P_\alpha=X^4-D$ one has $J=0$, which proves the remaining case of Corollary~\ref{cor:radicals-intro}.

\section{Cross-ratios and the exponent one}\label{sec:cross}

Suppose an odd degree $r=2e-1$, $e\ge2$, occurs in the definition of $r_\alpha$. Order the four branch values and give their ramification points the corresponding order. Denote the two cross-ratios by $y$ on the target and $x$ on the source. After separate changes of coordinates the resulting map sends
\[
 (0,1,\infty,x)\quad\text{to}\quad(0,1,\infty,y)
\]
with local degree $e$ at each marked point. We first describe the relation between $x$ and $y$ over $\Qbar$.

\subsection{A determinant for the two cross-ratios}
In the chosen coordinates the map has the form $t^e A(t)/B(t)$ with $A,B$ of degree at most $e-1$. The conditions at $1$ and $x$ say that $t^eA-B$ and $t^e A-yB$ vanish to order at least $e$ there, respectively. In the coefficient order $B,A$ these are $2e$ linear equations. Let $D_e(x,y)$ be their determinant, with entries
\[
 \binom{i}{j}c^{i-j}
 \begin{cases}-v&i<e,\\1&i\ge e,\end{cases}
 \qquad 0\le i<2e.
\]
Here $i$ indexes columns. The rows are indexed first by $(c,v)=(1,1)$ and then by $(c,v)=(x,y)$, with $0\le j<e$ in each block. An entry with $i<j$ is zero.

For $x,y\notin\{0,1,\infty\}$, vanishing of the determinant is also sufficient. Homogenize a nonzero solution to a pair of forms of degree $2e-1$. A constant ratio would require a common factor vanishing to order $e$ at least at three of the marked points, which is impossible. If the common factor has degree $s$, cancellation leaves a map whose total ramification at the four points is at least $4(e-1)-s$. Indeed, a zero of multiplicity $a$ in the common factor lowers the prescribed contribution by at most $a$. Riemann--Hurwitz gives total ramification $4(e-1)-2s$. Thus $s=0$, the four orders are exact, and no other point ramifies. Lemma~\ref{lem:unique} gives uniqueness.

For an $e$-element subset $S=\{c_1<\cdots<c_e\}$ of $\{0,\ldots,2e-1\}$ put
\[
 n(S)=\sum_{i=1}^e(c_i-i+1),\qquad
 k(S)=\#\{i:c_i\ge e\},\qquad
 V(S)=\prod_{i<j}\frac{c_j-c_i}{j-i}.
\]
The last number is a positive integer, being the determinant of the matrix of binomial coefficients $\binom{c_i}{j-1}$. Expanding along the lower block gives
\begin{equation}\label{eq:det}
 D_e(x,y)=\sum_S(-1)^{n(S)}V(S)V(S^c)\,x^{n(S)}y^{e-k(S)}.
\end{equation}
Indeed the lower minor contributes $x^{\sum c_i-\binom e2}$ and $(-y)^{e-k(S)}$, while the upper minor contributes $(-1)^{k(S)}$. The sign of the column shuffle completes the formula. For fixed $k$, the least possible $n$ is $k^2$, attained just once by taking the lowest $e-k$ columns below $e$ and the lowest $k$ columns above or equal to $e$. In particular the constant and linear terms in $x$ are $y^e-e^2xy^{e-1}$, and the leading term is $(-1)^{e^2}x^{e^2}$.

\subsection{An obstruction in every degree}
The next lemma is the arithmetic step. It allows us to exclude all the determinants at once.

\begin{lemma}\label{lem:diagonal}
If $u\in\Q^\times$ and $v_p(u)>0$ at some odd prime $p$, then $D_e(u,u)\ne0$ for every $e\ge2$.
\end{lemma}
\begin{proof}
Write $n=n(S)$ and $k=k(S)$. We claim that for $n\ge2$,
\begin{equation}\label{eq:valuation}
 v_p\bigl(V(S)V(S^c)\bigr)\ge v_p(e^2-1)-v_p(n!).
\end{equation}
Here is a direct proof of the divisibility underlying this estimate. List the positive integers among $c_i-i+1$ in reverse order as $\lambda_1\ge\cdots\ge\lambda_\ell>0$. Removing the initial triangular block from the binomial determinant and reversing both remaining orders gives $V(S)=P_\lambda(e)$, where
\[
 P_\lambda(E)=\det_{1\le i,j\le\ell}
 \binom{E-i+\lambda_i}{\lambda_i-i+j}.
\]
A binomial polynomial with negative lower entry is zero. In every nonzero determinant term the lower entries sum to $n$, so the product of their factorials divides $n!$. Hence $n!P_\lambda(E)\in\Z[E]$. If $\ell\ge2$, then $P_\lambda(1)=0$ since the first two rows are supported in the first column. If $\lambda_1\ge2$, then $P_\lambda(-1)=0$ since the first row vanishes.

Reflecting $S^c$ by $c\mapsto2e-1-c$ leaves $V(S^c)$ unchanged. The reflected set has the same $n$ as $S$ and interchanges $\ell$ and $\lambda_1$. This follows by considering the smallest missing element $e-\ell$ and the largest chosen element $e-1+\lambda_1$ of $S$. Since $n\ge2$, at least one of $\ell,\lambda_1$ is at least two. Thus one of the two integral polynomials obtained after multiplication by $n!$ is divisible by $E-1$, and one by $E+1$. An odd prime divides at most one of $e-1,e+1$. Using the integrality of the other determinant gives \eqref{eq:valuation}.

Divide \eqref{eq:det} at $x=y=u$ by $u^e$. The first two terms sum to $1-e^2$. For $n\ge2$ we have $k\le n/2$ since $n\ge k^2$, and
\[
 (n-k)v_p(u)\ge n/2>(n-1)/2\ge v_p(n!).
\]
By \eqref{eq:valuation} all remaining terms have strictly higher valuation than $1-e^2$. Their sum cannot cancel it.
\end{proof}

\begin{theorem}\label{thm:one}
Suppose the conjugates of a real quartic irrational $\alpha$ can be ordered with cross-ratio $y=a/b>0$, where $a,b$ are coprime squarefree positive integers. If $y\notin\{2,1/2\}$, then $\muthin(\alpha)=1$.
\end{theorem}
\begin{proof}
Suppose there were a cover of type \eqref{eq:pure-partition}. Galois acts by the same permutation on its four marked source and target points. Since $y$ is rational and its six transforms are distinct, every such permutation is a double transposition or the identity. Hence the source cross-ratio $x$ is rational as well.

At each prime where $y$ is integral, the leading coefficient of \eqref{eq:det} makes $x$ integral. Reduction of the constant and leading terms shows that $p\mid x$ exactly when $p\mid y$. Moreover $v_p(x)>v_p(y)>0$ is impossible, for then every term except $y^e$ has valuation greater than $e v_p(y)$, since $n\ge k$. Squarefreeness therefore gives $v_p(x)=v_p(y)$. At the remaining primes apply the same argument to $(1/x,1/y)$ by exchanging the markings $0,\infty$. We obtain $x=\pm y$. If $x<0$, every term in \eqref{eq:det} is positive, so $x=y$. At least one of $a,b$ has an odd prime factor. Applying Lemma~\ref{lem:diagonal} to $y$ or $1/y$ gives a contradiction. Now use Theorem~\ref{thm:quartic-spectrum}.
\end{proof}

\begin{corollary}\label{cor:two-roots}
Let $u,v>1$ be distinct squarefree integers. Then
\[
 \muthin(\sqrt u+\sqrt v)=
 \begin{cases}
 6/5 & v=2u\ \text{or}\ u=2v,\\
 1 & \text{otherwise}.
 \end{cases}
\]
\end{corollary}
\begin{proof}
The two square classes are independent. With $a=\sqrt u$ and $b=\sqrt v$, the four distinct conjugates $a+b,-a+b,-a-b,a-b$ have cross-ratio $v/u$. Its reduced numerator and denominator are squarefree. For the two exceptional ratios use \eqref{eq:jline} and Proposition~\ref{prop:harmonic}. Otherwise apply Theorem~\ref{thm:one}.
\end{proof}
In particular $u=2$ and varying odd primes $v$ give infinitely many distinct invariants with exponent $1$, since \eqref{eq:jline} has finite fibers.

\section{The quartic exponents above one}\label{sec:hurwitz}
We now vary the branch points. The determinant gives a model for the ordered Hurwitz curve. Its lowest terms describe the map at the three points where branch values coalesce. This description will allow us to distinguish the existence of a cover from the existence of one of \emph{least} degree.

\subsection{Passing to the invariant}
Let $X_e$ be the smooth projective model of $D_e(x,y)=0$, and write $\lambda_e:X_e\to\PP^1$ for the $y$-projection. This curve is geometrically integral and the map has degree $e^2$, unramified away from $0,1,\infty$. We explain this identification with the ordered Hurwitz space.

For four distinct ordered branch values, Liu and Osserman \cite[Proposition~1.1 and Theorems~1.2--1.3]{LO} give an irreducible Hurwitz space of genus-zero pure-cycle covers with the four indices $e$, and the number of covers up to source isomorphism is
\[
 e((2e-1)+1-e)=e^2.
\]
Normalizing the first three target points removes a $\PGL_2$ factor. Normalizing the first three ramification points then gives exactly the pair $(x,y)$ of Section~\ref{sec:cross}. The coordinates vary algebraically, and conversely the one-dimensional kernel of the contact equations recovers the map. There are no nonidentity deck transformations, since they must fix all four ramification points. The count is the same for every configuration of distinct values, by the topological classification of covers. Thus for each $y\ne0,1,\infty$ there are $e^2$ distinct roots in $x$, accounting for the full degree of \eqref{eq:det}. This proves the assertions, including geometric irreducibility by the irreducibility of the ordered space.

Reordering acts on $X_e$ by simultaneous transformations of $x,y$. The Klein four group acts trivially, and the induced group $\Gamma\simeq S_3$ acts faithfully on the $y$-line. All the transformations are defined over $\Q$. On smooth projective models we have
\[
\begin{CD}
 X_e @>{\lambda_e}>> \PP^1_y\\
 @VVV @VV{\mathcal J}V\\
 Y_e:=X_e/\Gamma @>{j_e}>> \PP^1_j
\end{CD}
\qquad \deg j_e=e^2,
\]
since both vertical maps have degree six.

\begin{proposition}\label{prop:descent}
Let $D$ be a Galois-stable set of four geometric points of $\PP^1$ with invariant $j\ne0,1728$. There is a degree-$(2e-1)$ map over $\Q$ with branch set $D$ and partitions \eqref{eq:pure-partition} if and only if $j\in j_e(Y_e(\Q))$.
\end{proposition}
\begin{proof}
Choose an ordering with cross-ratio $y$. A geometric cover of this fixed target, up to change of coordinates on the source, gives a point of $X_e$ above $y$. Since the six transforms of $y$ are distinct, every $\Gamma$-orbit above $j$ has just one point above $y$. Changing the ordering by a double transposition changes neither coordinate. Lemma~\ref{lem:unique} identifies the resulting normalized maps. This gives a bijection of the geometric cover classes for $D$ with the fiber of $j_e$, independent of the ordering and compatible with Galois action.

A rational point of this fiber gives a Galois-invariant class. For each conjugate there is a unique source isomorphism over the fixed target, since the deck group is trivial. Uniqueness gives the cocycle condition. Galois descent gives a map $C\to\PP^1$ over $\Q$ with $C$ a smooth genus-zero curve. The pullback of a rational point has odd degree $2e-1$. Adding $e-1$ times a canonical divisor gives a rational divisor of degree one, which is linearly equivalent to an effective divisor by Riemann--Roch. Thus $C\simeq\PP^1$ over $\Q$. The converse follows by taking the class of the given map.
\end{proof}

This proves that $r_\alpha$ depends only on $j_\alpha$ outside the two special values. Those values were settled in Section~\ref{sec:quartic}. It also gives a finite test for $\muthin(\alpha)>\tau$ for any fixed rational $\tau>1$. Outside $j=0,1728$, for each degree in Corollary~\ref{cor:finite-degree-test}, one can solve \eqref{eq:det} for a chosen ordering of the branch points and test the finitely many orbits for Galois invariance in a common splitting field. Only a single fiber of each $j_e$ is needed for this test.

\subsection{The points over infinity and the genus}
\begin{proposition}\label{prop:genus}
The fiber of $j_e$ above infinity consists of $e$ rational points, one of each local degree $1,3,5,\ldots,2e-1$. Moreover,
\[
 g(Y_e)=\left\lfloor\frac{e^2-6e+12}{12}\right\rfloor.
\]
\end{proposition}
\begin{proof}
At $y=0$ the lowest powers of $x$ for the successive powers $y^{e-k}$ in \eqref{eq:det} are $x^{k^2}$, with nonzero coefficients. For $1\le k\le e$, substitute $y=z^{2k-1}$ and $x=zw$. The minimum of
\[
 i^2+(2k-1)(e-i),\qquad 0\le i\le e,
\]
is attained exactly at $k-1,k$. After dividing out the lowest power of $z$, the equation at $z=0$ is
\[
 w^{(k-1)^2}(a+b w^{2k-1})=0,\qquad ab\ne0.
\]
The $2k-1$ nonzero roots are simple, so each lifts to a local power series. The substitutions $z\mapsto\zeta z$ for $\zeta^{2k-1}=1$ permute the corresponding branches transitively by their distinct leading terms in $x$. They give one point on the normalization of local degree $2k-1$. The degrees sum to $e^2$, and symmetry gives the same list over $1,\infty$. Riemann--Hurwitz yields $2g(X_e)-2=e^2-3e$.

Each transposition of $\Gamma$ fixes one of the three boundary values $0,1,\infty$ and exchanges the other two. It fixes all $e$ points over its fixed boundary value, since their local degrees are distinct. Their stabilizers have order two. Passing to the quotient preserves the listed local degrees, since $\mathcal J$ also has local degree two at the boundary. The degrees distinguish the points over $j=\infty$, so all are rational.

Away from the boundary, a transposition fixes at most one pair $(x,y)$, since its fractional linear transformation has only one further fixed point. Each of the two elements of order three fixes at most four pairs. Here the pairs distinguish the points, by the simple-root property above. The total interior ramification $R$ for $X_e\to Y_e$, obtained by summing fixed-point counts over nonidentity elements, satisfies $0\le R\le 3+2\cdot4=11$. Hence
\[
 12g(Y_e)= e^2-6e+12-R.
\]
Taking integer parts proves the formula.
\end{proof}

Thus $Y_e$ is a projective line over $\Q$ for $2\le e\le5$, has genus one for $e=6,7$, and has genus at least two for $e\ge8$. In the last case Faltings' theorem \cite{Faltings} and Proposition~\ref{prop:descent} give the finiteness assertion of Theorem~\ref{thm:quartic-main} for each $r=2e-1\ge15$.

\subsection{The two curves of genus one}
\begin{lemma}\label{lem:ranks}
Both $Y_6$ and $Y_7$ have infinitely many rational points.
\end{lemma}
\begin{proof}
We give equations for these curves. We use the classical relation between maps with prescribed critical points and polynomial solutions of second-order differential equations \cite{Scherbak}. Here it leads to determinants of order only six and seven.

Move one ramification point to infinity and translate the source so that the other three are the roots of $A(X)=X^3+pX+q$. Write the map as $P/Q$. After a change of target coordinates, $\deg P=2e-1$ and $\deg Q=e-1$, since the local degree at infinity is $e$. The Wronskian $P'Q-PQ'$ is a nonzero multiple of $A^{e-1}$. Differentiating it shows that
\[
 \frac{AP''-(e-1)A'P'}{P}=\frac{AQ''-(e-1)A'Q'}{Q}.
\]
Coprimality makes this common function a polynomial of degree at most one. Comparing leading terms shows that $P,Q$ solve
\begin{equation}\label{eq:ode}
 A u''-(e-1)A'u'+\bigl((e-1)(2e-1)X+b\bigr)u=0
\end{equation}
for a scalar $b$. Changing the basis of the pencil does not affect the equation. Scaling the source acts on $(b,p,q)$ with weights $(1,2,3)$, as one sees by substitution.

The weighted triple is independent of which marked point is placed at infinity. Indeed, each double transposition is induced by projective transformations on both the source and target lines. These transformations intertwine the map by Lemma~\ref{lem:unique}. The Klein four group is transitive on the markings. Once infinity is chosen, centering the remaining three points leaves only scaling. Consequently the triple defines a rational map over $\Q$ from $Y_e$ to the weighted projective plane. It is generically injective, since two independent solutions of \eqref{eq:ode} span the solution space at an ordinary point and thus determine the pencil up to a change of target coordinate. Its ramification points and their images recover the unordered configuration.

The operator in \eqref{eq:ode} preserves the polynomials of degree at most $e-1$ and kills $Q$. Write $L_e(b,p,q)$ for its determinant on that space. Column $i$, indexed from $0$, has entries
\[
 (i-e+1)(i-2e+1),\quad b,\quad p\,i(i-e),\quad q\,i(i-1)
\]
in rows $i+1,i,i-1,i-2$, respectively, omitting rows outside the matrix. Expanding gives
\begin{align*}
 L_6(1,p,q)&=9856000q^2+(3702400p+18304)q\\
 &\quad+2338875p^3+172315p^2+1001p+1,\\
 L_7(1,p,q)&=209952000q^2+(1585059840p^2+35717760p+56160)q\\
 &\quad+74794752p^3+1012752p^2+2184p+1.
\end{align*}
The determinant has weighted degree $e$. In both cases the terms of weight $e$ in $p,q$ show that $L_e(0,p,q)$ is not identically zero, so the line $b=0$ meets the determinant curve in a finite set. We may therefore take $b=1$ generically. The discriminants in $q$, divided by $576^2$ and $8640^2$, respectively, are
\begin{align*}
 f_6(p)&=-277921875p^3+20840625p^2+289575p+891,\\
 f_7(p)&=33656103936p^4+675373248p^3+8081424p^2+29172p+31.
\end{align*}
They are squarefree, so both determinant curves are geometrically integral on this chart. Generic injectivity in characteristic zero now identifies $Y_e$ birationally with $w^2=f_e(p)$.

The discriminants of $f_6,f_7$ are $2^{16}3^{16}5^{12}7^3\,11$ and $-2^{28}3^{33}5^{12}7^4\,11^2$, respectively. At two primes of good reduction the smooth models have
\[
 \#Y_6(\mathbb F_{13})=19,\quad \#Y_6(\mathbb F_{17})=21,\quad
 \#Y_7(\mathbb F_{13})=19,\quad \#Y_7(\mathbb F_{17})=24.
\]
These counts follow by summing $1+(\frac{f_e(a)}{\ell})$ for $0\le a<\ell$ and adding the points at infinity, one in degree three and $1+(\frac{\operatorname{lc}(f_7)}{\ell})$ in degree four. At $\ell=13$ the leading coefficient of $f_7$ vanishes, but the reduced binary quartic has a simple zero at infinity, giving one point there. Choose a rational point over $j=\infty$ as origin. Reduction is injective on prime-to-$\ell$ torsion at a good prime $\ell$ \cite[Chapter~VII, Proposition~3.1]{Silverman}. Each pair of orders is coprime, and neither prime divides the other reduction order. Thus rational torsion is trivial in each case. A second rational point above infinity has infinite order.
\end{proof}

\subsection{Realizing the least degree}
We first show how to pass from a rational invariant to an irreducible quartic with a real root.

\begin{lemma}\label{lem:realize-j}
Every $j\in\Q$ is the invariant of the conjugates of a real quartic irrational.
\end{lemma}
\begin{proof}
Choose $E:Y^2=X^3+AX+B$ over $\Q$ with invariant $j$. For instance, outside $0,1728$ take $A=-3c$, $B=-2c$, $c=j/(j-1728)$. For $0,1728$ use $(A,B)=(0,1),(1,0)$, respectively. Over $\Q(t)$ put $D=t^3+At+B$. The twist
\[
 E_D:Y^2=X^3+D^2AX+D^3B
\]
has the point $U=(Dt,D^2)$. Lines through $-U$ give the quotient by $P\mapsto U-P$. In the slope coordinate $z$, substituting $Y=z(X-Dt)-D^2$ and removing the known intersection gives a quadratic in $X$ with discriminant
\[
 z^4-6Dt z^2-8D^2z-3D^2t^2-4D^2A.
\]
The four branch slopes correspond to the four halves of $U$. Over $\Qbar(t,\sqrt D)$ the twist becomes $E$ and $U$ becomes its generic point $(t,\sqrt D)$. The halves form a single orbit because $[2]:E\to E$ has integral source and degree four. Thus the quartic is irreducible even over $\Qbar(t)$. Hilbert irreducibility gives arbitrarily large positive integral specializations preserving irreducibility \cite{SerreMW}. The constant term is then negative, giving a real root. The double cover has invariant $j$ by construction.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:quartic-main}]
For $2\le e\le7$ we seek rational points of $Y_e$ whose images under $j_e$ avoid all $j_f(Y_f(\Q))$ for $2\le f<e$. We omit the fibers over $0,1728,\infty$ throughout.

First, $j_e$ cannot factor through any $j_f$, even over $\Qbar$. Otherwise $f^2\mid e^2$. The only possibilities $(e,f)$ are $(4,2),(6,2),(6,3)$. A point of local degree $w$ above infinity on $Y_f$ would require points on $Y_e$ with degrees divisible by $w$ and summing to $w(e/f)^2$. For $(4,2)$ take $w=3$. Only $3$ is available, whereas $12$ is required. For $(6,2)$ take $w=3$ again. The available degrees $3,9$ sum to less than $27$. For $(6,3)$ take $w=5$. Only $5$ is available, whereas $20$ is required.

Consider the normalizations of the components of $Y_e\times_{\PP^1_j}Y_f$. Each maps to $Y_e$ with degree at least two by nonfactorization. For $e\le5$ the curve $Y_e$ is a projective line, so Hilbert irreducibility avoids the images of their rational points simultaneously. Here and below one may discard the finitely many parameters over which normalization changes a fiber.

For $e=6,7$ every geometric component ramifies over $Y_e$. Indeed, above the point of local degree one over infinity on $Y_e$, the pullback has exactly one unramified point in total, since $Y_f$ has exactly one such point. An unramified component of degree at least two would require at least two. Riemann--Hurwitz now gives genus at least two on each component. Applying Faltings over a common field of definition shows that only finitely many rational pairs occur. Lemma~\ref{lem:ranks} supplies infinitely many remaining rational points of $Y_e$.

The maps $j_e$ have finite fibers. Lemma~\ref{lem:realize-j} and Proposition~\ref{prop:descent} therefore give infinitely many invariants for which $r_\alpha=2e-1$ in each case. The exponent $1$ was treated in Corollary~\ref{cor:two-roots}, and Proposition~\ref{prop:genus} gave finiteness for the remaining degrees.
\end{proof}

\section{Counting quartic targets}\label{sec:density}

For each fixed $r=2e-1$, the existence of a cover in \eqref{eq:pure-partition} puts a thin-set condition on the coefficients of the quartic. Indeed, over the open set of squarefree binary quartics up to scalar, the space of such covers with target coordinate retained has degree $e^2$. It is geometrically irreducible by \cite{LO}, first ordering the roots and then taking the finite quotient by $S_4$. One can construct the ordered space over $\Q$ by normalizing the first three ramification points as above. A map over $\Q$ gives a rational point of the quotient. Thus \cite[Theorem~1.1]{BCSSV} gives a bound $O_r(B^4(\log B)^C)$ in projective coefficient height. We obtain a further saving by first counting pairs of invariants and then bounding the number of forms with each pair.

Write the primitive integral polynomial as
\[
 aX^4+bX^3+cX^2+dX+f,\qquad a>0,\qquad
 \max(a,|b|,|c|,|d|,|f|)\le B.
\]
We now use the integral invariants
\[
 I=c^2-3bd+12af,\qquad J=72acf+9bcd-27ad^2-27b^2 f-2c^3.
\]
They are $a^2,a^3$ times the monic invariants, respectively. Thus the formulas for $j$ and the rational-root test are unchanged after rescaling the test variable by $a$. Put $\Delta=(4I^3-J^2)/27$, the discriminant, and assume $\Delta\ne0$. Define the cubic \'etale algebra
\[
 K=\Q[X]/(X^3-432IX-1728J),\qquad D_K=|\disc K|,
\]
where the discriminant is that of the maximal order.

\begin{lemma}\label{lem:forms}
For fixed $I,J$ as above, the number of coefficient vectors of height at most $B$ is
\[
 \ll_\eta B^{1+\eta}D_K^{0.113}\qquad(\eta>0).
\]
If $K$ is not a field, the factor $D_K^{0.113}$ can be omitted.
\end{lemma}
\begin{proof}
Put $U=3b^2-8ac$ and $V=b^3-4abc+8a^2d$. The classical relation between the seminvariants of a binary quartic \cite{CF} is
\[
 27V^2=U^3-48a^2IU-64a^3J.
\]
For fixed $a$, the pair $(3U,27V)$ is an integral point of
\[
 E_a:\quad Y^2=X^3-432a^2IX-1728a^3J.
\]
The cubic algebra obtained from the right hand side is $K$ for every $a$, by scaling $X$ by $a$. This independence is useful because the discriminant of the displayed equation can be much larger than $D_K$.

Here we use the estimates of Brumer--Kramer and Helfgott--Venkatesh in the forms given in \cite[\S5, Theorems~5.1--5.2]{BST}. Writing $D_a$ for the absolute discriminant of the equation, we have $D_a\ll B^{12}$ and
\begin{align*}
 \operatorname{rank} E_a(\Q)&\le
   \log_2|\operatorname{Cl}(K)[2]|+2\omega(D_a)+2,\\
 \#E_a(\Z)&\ll_\delta D_a^\delta
             \exp\bigl((0.279+\delta)\operatorname{rank} E_a(\Q)\bigr).
\end{align*}
Here $\omega$ counts distinct prime divisors. For a cubic field, \cite[Theorem~1.1]{BST} gives $|\operatorname{Cl}(K)[2]|\ll D_K^{0.279}$. For a product the bound is $O_\delta(D_K^\delta)$ by quadratic genus theory. Since $0.279^2/\log 2<0.113$ and $C^{\omega(n)}\ll_{C,\delta} n^\delta$ for fixed $C>1$, the asserted factor bounds the number of pairs $(U,V)$ up to $O_\eta(B^\eta)$.

For each pair it remains to count $b$. We can then recover $c,d,f$ successively from $U,V,I$. We have $3b^2\equiv U\bmod a$ and $\gcd(a,b)\mid\Delta$. The latter follows since the discriminant polynomial vanishes identically at $a=b=0$. There are
\[
 \ll_\eta a^\eta\gcd(a,\Delta)
\]
possible residue classes of $b$ modulo $a$. To see this, first divide the congruence by $\gcd(3,a)$, at a cost of at most three lifts. Modulo a prime power $\ell^s$ in the new modulus, if a root has valuation $h<s/2$, dividing by $\ell^{2h}$ leaves at most four roots among the units and hence at most $4\ell^h$ lifts. If the right side vanishes modulo $\ell^s$, there are $\ell^{\lfloor s/2\rfloor}$ roots, all divisible by $\ell^{\lceil s/2\rceil}$. In either case, for any admissible class, apart from the factor four, the bound is at most the $\ell$-part of $\gcd(a,\Delta)$. Multiplication over the primes proves the claim, since $4^{\omega(a)}\ll_\eta a^\eta$. Each class supplies $O(B/a)$ integers. Finally,
\[
 \sum_{a\le B}\frac{\gcd(a,\Delta)}a
 \le \sum_{d\mid |\Delta|}\sum_{m\le B/d}\frac1m
 \ll_\eta B^\eta,
\]
by the divisor bound and $|\Delta|\ll B^6$. Adjusting $\eta$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:density}]
We separate the two special invariants. For $I=0$ fix $b,c,d$ and use $12af=3bd-c^2$. The divisor bound gives $O_\eta(B^{3+\eta})$ forms when the right side is nonzero. Otherwise $f=0$ and $a,b,d$ determine $c$ up to sign. When $J=0$, the algebra $K$ has a rational factor, and $O(B^2)$ choices of $I$ give the same bound by Lemma~\ref{lem:forms}.

Suppose $IJ\ne0$. For $r_\alpha=3$ the test polynomial has a nonzero integral root $Z$ because it is monic. Its equation gives
\[
 |Z|\ll B,\qquad Z\mid 3I^2,\qquad
 J=\frac{Z^4-6IZ^2-3I^2}{4Z}.
\]
Consequently there are $O_\eta(B^{2+\eta})$ possible pairs $(I,J)$. For these pairs we have the additional saving
\begin{equation}\label{eq:small-disc}
 D_K\ll B^4.
\end{equation}
Indeed, substitution gives
\[
 \Delta=-\frac{(I-Z^2)^3(9I-Z^2)}{432Z^2}.
\]
Let $g=\gcd(I,Z)$. Outside $2,3$, every prime dividing $Z$ divides $g$, and its exponent in $D_K$ is at most two by tame ramification. A prime $\ell>3$ dividing $D_K$ but not $Z$ divides one of the two factors in the numerator, since the discriminant of the defining cubic equals $2^{12}3^{12}\Delta$. In particular $\ell\nmid I$. The reduced cubic has a double and a simple root, since a triple root would force $\ell\mid I$. Hensel's lemma splits off a linear factor, so $v_\ell(D_K)\le1$. The contributions from $2,3$ are bounded in fixed degree. Both numerator factors are divisible by $g$, so
\[
 D_K\ll g^2\left|\frac{I-Z^2}{g}\frac{9I-Z^2}{g}\right|\ll B^4.
\]
By Lemma~\ref{lem:forms} and \eqref{eq:small-disc}, this case contributes $O_\eta(B^{3+4(0.113)+\eta})$.

For the remaining cases only finitely many $r_\alpha=2e-1\ge5$ occur for a given $\varepsilon$, by Corollary~\ref{cor:finite-degree-test}. For each such $e$ the number of $j\in j_e(Y_e(\Q))$ of height at most $T\ge2$ is $O_e(T^{2/9})$. Indeed, on a rational source the degree $e^2\ge9$ gives this by height functoriality. In genus one the canonical height and finite generation give a power of $\log T$, and in higher genus the count is bounded.

For fixed $j\ne0,1728$ the nonzero pairs $(I,J)$ have the same ratio $J^2/I^3$. Each is of the form $(s^2I_0,s^3J_0)$ for a fixed pair and some nonzero integer $s$. To see this, remove all common factors of weights two and three. Any two remaining pairs differ by a rational scaling, since $v^2=u^3$ for the ratios $u,v$ of their respective entries gives $(u,v)=((v/u)^2,(v/u)^3)$. Primitivity in these weights forces the scaling to be a unit. As $H(j)\ll\max(|I_0|^3,|J_0|^2)$, the number of pairs is $O(B H(j)^{-1/6})$. Summing over dyadic intervals up to $H(j)\ll B^6$ gives
\[
 \ll_e B\sum_{\substack{T=2^i\ll B^6\\ i\ge0}} T^{2/9-1/6}
 \ll_e B^{4/3}
\]
pairs. Here $D_K\ll B^6$ suffices in Lemma~\ref{lem:forms}. The two exponents, $3+4(0.113)+\eta$ and $1+4/3+6(0.113)+\eta$, are strictly below $7/2$ for small enough $\eta$. Each form contributes at most four real roots.

For comparison, the total count is $\asymp B^5$. For the lower bound take primitive forms Eisenstein at $2$ with positive leading and negative constant coefficient. These congruence and sign conditions occupy positive volume after scaling, and removing common odd factors by M\"obius inversion gives the positive factor $\prod_{\ell>2}(1-\ell^{-5})$ over odd primes. Each such form has a real root.
\end{proof}

\section{Counting rational points in shrinking intervals}\label{sec:count}
We turn from varying the target to counting near a fixed real algebraic irrational $\alpha$. Throughout, $B$ tends to infinity and $\kappa>0$ is fixed. Write
\[
 \mathcal I(B,\kappa)=\{t\in\Q:H(t)\le B,\ |t-\alpha|<B^{-\kappa}\}.
\]
We first count rational points on the source of a cover. Passing to distinct image points requires some care, since a parameter may have several rational preimages. In Section~\ref{sec:groups} we will do this by counting specialization groups.

\subsection{A local lattice count}
The following elementary form of local distribution on the line keeps track of congruence classes. These are needed because the height of a rational image involves cancellation. For more general local distribution results see \cite{HdS}.

\begin{lemma}\label{lem:triangle}
Let $\beta$ be a real algebraic irrational, $R\ge1$ an integer and $(a,b)$ a fixed residue class modulo $R$ with $\gcd(a,b,R)=1$. Suppose $Q\asymp B^u$ and $\delta\asymp B^{-v}$, where $0<v<2u$. Put $X=Q\sqrt\delta$. The number of coprime pairs $(p,q)\equiv(a,b)\bmod R$ with
\[
 0<q\le Q,\qquad |p-\beta q|<\delta q
\]
is, for every $\epsilon>0$,
\[
 \rho_R X^2+O_\epsilon(X B^\epsilon),\qquad
 \rho_R=\frac1{R^2\zeta(2)}\prod_{\ell\mid R,\ \ell\ {\rm prime}}
                         (1-\ell^{-2})^{-1}.
\]
\end{lemma}
\begin{proof}
Apply the unimodular change of variables
\[
 (p,q)\longmapsto(q\sqrt\delta,(p-\beta q)/\sqrt\delta).
\]
The region is now the triangle $0<s\le X,\ |t|<s$, of area $X^2$. Let $\lambda$ be the length of a shortest nonzero vector of the transformed lattice. We have $\lambda\ll1$ by Minkowski's theorem. For a shortest vector, $q\ne0$ once $B$ is large and $|q|\ll\delta^{-1/2}$. Roth's theorem gives
\[
 \lambda^2\ge |q(p-\beta q)|\gg_\eta |q|^{-\eta}.
\]
Consequently $\lambda\gg_\epsilon B^{-\epsilon}$ for every $\epsilon>0$.

Complete a shortest vector to a lattice basis, subtracting a multiple of the first vector so that the component of the second along the first has length at most $\lambda/2$. The perpendicular component has length $1/\lambda$. Both the basis matrix and its inverse thus have norm $O(1/\lambda)$. In these coordinates the triangle has perimeter and radius $O(X/\lambda)$ and unchanged area. A unimodular integral change of basis preserves primitivity and takes a primitive residue class to another such class.

Use M\"obius inversion to remove common divisors $h$. Only $(h,R)=1$ and $h\ll X/\lambda$ occur, as the origin is excluded. After division by $h$, the lattice points lie in a single class modulo $R$. Counting by squares of side $R$, the main term is $X^2/(hR)^2$ with error $O_R(1+X/(h\lambda))$ from the boundary. Summation and extension of the main sum to infinity give the asserted constant and error $O_R((X/\lambda)\log(2X/\lambda))$. The bound for $\lambda$ finishes the proof.
\end{proof}

\subsection{Counting on a cover}
Let $\pi:C\to\PP^1$ be a cover of degree $r\ge1$. When $C\simeq\PP^1$ over $\Q$, fix a rational coordinate and write $\pi=f$. At each real preimage $\beta$ of $\alpha$ put
\[
 d_\beta=\frac2r-\frac{\kappa}{e_\beta(f)},\qquad
 d_\pi=\max_\beta d_\beta.
\]
Set $d_\pi=-\infty$ if the real fiber is empty or $C$ is not a projective line over $\Q$. Different rational preimages of a given value are counted separately.

\begin{proposition}\label{prop:source}
Let $A_\pi(B,\kappa)$ denote the number of $P\in C(\Q)$ with $\pi(P)\in\mathcal I(B,\kappa)$. If $d_\pi>0$, then for some $\eta>0$,
\[
 A_\pi(B,\kappa)=c_\pi B^{d_\pi}+O(B^{d_\pi-\eta}),\qquad c_\pi>0.
\]
If $d_\pi=0$, the count is $O(1)$. If $d_\pi<0$, the count is eventually zero.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:positive-genus} applies to positive-genus sources, since $B^{-\kappa}\le H(t)^{-\kappa}$. A fixed finite set of rational values eventually misses the interval. Thus we need only treat a rational map with nonempty real fiber. Compactness reduces the count to disjoint small neighborhoods of the real preimages. Each $\beta$ is finite and irrational.

Write $f=[A:C_0]$ using coprime integral binary forms of degree $r$ and put $R=|\Res(A,C_0)|$. For primitive $(p,q)$ the positive gcd of $A(p,q),C_0(p,q)$ divides $R$. Indeed, the Sylvester matrix gives integral combinations of the two forms equal to $R p^{2r-1}$ and $R q^{2r-1}$. Thus in a primitive residue class $\mathbf a$ modulo $R$ the gcd equals
\[
 g_{\mathbf a}=\gcd(A(\mathbf a),C_0(\mathbf a),R).
\]
Put $L(s)=\max\{|A(s,1)|,|C_0(s,1)|\}$. For $s=p/q$ with $q>0$ in this class,
\[
 H(f(s))=q^r L(s)/g_{\mathbf a}.
\]
Near $\beta$, write $f(s)-\alpha=c_\beta(s-\beta)^e(1+O(|s-\beta|))$ with $e=e_\beta(f)$ and $c_\beta\ne0$. Set
\[
 \delta=|c_\beta|^{-1/e}B^{-\kappa/e},\qquad
 Q=(g_{\mathbf a}/L(\beta))^{1/r} B^{1/r}.
\]
Since $L$ is locally Lipschitz and positive, the admissible region lies between the triangles in Lemma~\ref{lem:triangle} obtained by multiplying both $Q,\delta$ by $1-C\delta$ and $1+C\delta$ for a sufficiently large constant $C$.

When $d_\beta>0$, summing the lemma over primitive residue classes gives the contribution
\[
 c(f,\beta) B^{d_\beta}
 +O_\epsilon\bigl(B^{d_\beta-\kappa/e}+B^{d_\beta/2+\epsilon}\bigr),
\qquad
 c(f,\beta)=
 \frac{\rho_R\sum_{\mathbf a}g_{\mathbf a}^{2/r}}
 {|c_\beta|^{1/e}L(\beta)^{2/r}}.
\]
When $d_\beta\le0$, spacing of reduced fractions with denominator $O(Q)$ gives $O(1+Q^2\delta)=O(1)$ points. For $d_\beta<0$ Roth excludes them eventually, since $r\kappa/e>2$. Summing over the branches proves the result with $c_\pi$ the sum of $c(f,\beta)$ over the maximizing branches.
\end{proof}

\subsection{Optimization over thin sets}
\begin{theorem}\label{thm:counts}
Put $\theta=\muthin(\alpha)$ and $m=[\Q(\alpha):\Q]$. If $0<\kappa<\theta$, then $N_M(B,\kappa)\ll_{\alpha,M,\kappa}B^{D_\alpha(\kappa)}$ for every thin set $M$, where
\[
 D_\alpha(\kappa)=
 \begin{cases}
 1-\kappa/2 & m=2,\\
 \max\{1-\kappa,\ 2/3-\kappa/2,\ 1/2-\kappa/3\}& m=3,\\
 \max\{1-\kappa,\ 2/r_\alpha-2\kappa/(r_\alpha+1)\}&m=4,\\
 1-\kappa&m\ge5.
 \end{cases}
\]
The second quartic term is omitted when $r_\alpha=\infty$. One fixed finite union of rational images attains $\asymp B^{D_\alpha(\kappa)}$ for every $0<\kappa<\theta$. At $\kappa=\theta$ the count is $O(1)$, and for $\kappa>\theta$ it is eventually zero.
\end{theorem}
\begin{proof}
A degree-$r$ map has at most $r$ inputs per output, so Proposition~\ref{prop:source} gives matching orders of magnitude for its image. We must maximize the lines $2/r-\kappa/e$ while they are positive. A line with $2e/r\le1$ lies below $1-\kappa$ on $[0,1]$, by comparison at the two endpoints. A translated square realizes $1-\kappa$.

For $m=2$, compare at $0,2$ using $r\ge2$ and $e\le r$. A conic from \eqref{eq:quadratic-conic} with a rational point gives equality. For $m=3$, Lemma~\ref{lem:ramification} gives $e\le1,2,3$ for $r=2,3,4$, respectively. In degree three take the Newton map $N(s)=s-P(s)/P'(s)$ of the minimal polynomial. It has degree three and $N'=PP''/(P')^2$ has a simple zero at $\alpha$. McMullen's map gives $(r,e)=(4,3)$. Every higher degree is dominated by this last line by comparison at $0,3/2$. This proves Theorem~\ref{thm:cubic-count} as well.

For $m=4$ the only other lines come from \eqref{eq:pure-partition}. The line for $r_\alpha$ dominates them on $[0,\theta]$ by the same endpoint comparison. For $m\ge5$ the translated square suffices. Taking the union of the indicated images proves simultaneous attainment. The two remaining cases follow from Proposition~\ref{prop:source} and $2e/r\le\theta$.
\end{proof}

The bound at $\kappa=\theta$ concerns one interval at a time. As $B$ varies, bounded counts need not imply finiteness of the union.

\section{Specialization with a prescribed Galois group}\label{sec:groups}

Let $L/\Q(T)$ be a finite Galois extension with group $G$. For $H\le G$ write $\pi_H:C_H\to\PP^1$ for the normalization in $L^H$. Here we allow a normal integral curve with a larger constant field, in which case $C_H(\Q)$ is empty and we set $d_H=-\infty$. Otherwise put $d_H=d_{\pi_H}$ as in Section~\ref{sec:count}. At an unramified $t\in\Q$ the decomposition group $G_t\le G$ is well defined up to conjugacy. It is the Galois group of the residue field. Write $N_H(B,\kappa)$ for the number of such $t\in\mathcal I(B,\kappa)$ with $G_t$ conjugate to $H$.

\begin{theorem}\label{thm:groups}
If $d_H>0$, then for some $\eta>0$,
\[
 N_H(B,\kappa)=\frac{c_{\pi_H}}{[N_G(H):H]} B^{d_H}
                +O(B^{d_H-\eta}),
\]
where $N_G(H)$ is the normalizer of $H$ and $c_{\pi_H}$ is as in Proposition~\ref{prop:source}. If $d_H=0$ the count is bounded, and if $d_H<0$ it is eventually zero.
\end{theorem}
\begin{proof}
Outside the branch locus the rational points of $C_H$ over $t$ correspond to the cosets in $G/H$ fixed by $G_t$. This follows from the action of the absolute Galois group on the geometric fiber of the Galois cover, after choosing a point of that fiber. Thus a lift exists exactly when $G_t$ is contained in a conjugate of $H$. If $G_t$ is conjugate to $H$, there are exactly $[N_G(H):H]$ lifts.

The possible overcount comes from proper subgroups $K<H$. We show that it is of smaller order whenever $d_H>0$. The map $C_K\to C_H$ has degree $a=[H:K]\ge2$. If $C_K$ is rational over $\Q$, a real point of $C_K$ above $\alpha$ has local degree for $\pi_K$ at most $ae$, where $e$ is the local degree for $\pi_H$ at its image. Consequently
\[
 d_K\le \frac{d_H}{a}\le \frac{d_H}{2}.
\]
If $C_K$ is not rational over $\Q$, its contribution vanishes eventually. Proposition~\ref{prop:source} therefore bounds the number of parameters from all proper subgroups by $O(B^{d_H/2})$. Each has at most $[G:H]$ lifts. Removing these and dividing by $[N_G(H):H]$ proves the formula. The bounded and vanishing cases follow directly by counting lifts.
\end{proof}

\begin{corollary}\label{cor:fullimages}
Let $M$ be a finite union of full images of rational points under covers of the line, up to finitely many changes. Write $d$ for the largest $d_\pi$ of its constituent maps. If $d>0$, then $N_M(B,\kappa)=cB^d+O(B^{d-\eta})$ for some $c,\eta>0$.
\end{corollary}
\begin{proof}
Take a common Galois closure of the function field extensions. Away from finitely many parameters, membership in $M$ is determined by whether the decomposition group fixes a coset in at least one of the corresponding permutation representations. Sum Theorem~\ref{thm:groups} over the eligible conjugacy classes. Proposition~\ref{prop:source} and the bounded sizes of the fibers show that the largest exponent is exactly $d$.
\end{proof}

\begin{corollary}\label{cor:onepoly}
For every real algebraic irrational $\alpha$ there is a single absolutely irreducible $F\in\Q[T,X]$ such that for every $0<\kappa<\muthin(\alpha)$ the number of $t\in\mathcal I(B,\kappa)$ with $F(t,X)$ reducible is
\[
 c_\kappa B^{D_\alpha(\kappa)}+O_\kappa(B^{D_\alpha(\kappa)-\eta_\kappa})
\]
with $c_\kappa,\eta_\kappa>0$. For every fixed irreducible polynomial the number of parameters where the generic group drops is $O(B^{D_\alpha(\kappa)})$ in this range.
\end{corollary}
\begin{proof}
Use the maps attaining Theorem~\ref{thm:counts}. We may choose their fiber product to be geometrically integral. Indeed, the degrees three and four in the cubic case are coprime, so the two function fields remain linearly disjoint over $\Qbar(T)$. In the quartic case there is at most one odd-degree map besides the translated square. In either case choose the translation $a<\alpha$ off the finite branch locus of the other maps. The quadratic extension defined by $\sqrt{T-a}$ is ramified at $a$, whereas the other compositum is unramified there. This proves the assertion on the generic fiber. In the cases requiring just one map there is nothing to check.

Take a primitive element for the compositum over $\Q(T)$ and clear denominators in its minimal polynomial, removing the content. Geometric integrality gives absolute irreducibility. Away from finitely many parameters the action on the roots specializes as the action on the fiber of the composite cover. A rational point in any factor gives a fixed point on a quotient of this permutation set of size at least two. Since every quotient of a transitive action is transitive, the action on the full fiber must be intransitive. Thus the union in Theorem~\ref{thm:counts} supplies the lower bound for reducibility. The upper bound for all group drops follows from Theorems~\ref{thm:hilbert-prelim} and~\ref{thm:counts}. Summing Theorem~\ref{thm:groups} over the intransitive subgroups now gives the asymptotic formula.
\end{proof}

For comparison, applying Proposition~\ref{prop:source} to the identity map gives, for $0<\kappa<2$,
\[
 \#\mathcal I(B,\kappa)\sim
 \frac{B^{2-\kappa}}{\zeta(2)\max(1,|\alpha|)^2}.
\]
Thus the exceptional proportion tends to zero at every such scale. Below $\muthin(\alpha)$ the optimal decay exponent for this proportion is $2-\kappa-D_\alpha(\kappa)$.

\section{Sharp Hilbert specialization thresholds}\label{sec:hilbert}

\subsection{A height-dependent radius}
For $\kappa>0$, let
\[
 \mathcal A_{\alpha,\kappa}
 =\{t\in\Q:0<|t-\alpha|<H(t)^{-\kappa}\}.
\]
The next theorem gives the specialization interpretation of the optimized exponent.

\begin{theorem}\label{thm:sharp-windows}
Let $\alpha$ be a real algebraic irrational and put $\theta=\muthin(\alpha)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item If $\kappa>\theta$, then, for every fixed irreducible $F(T,X)\in\Q(T)[X]$ of positive $X$-degree, all but finitely many $t\in\mathcal A_{\alpha,\kappa}$ give a defined specialization of the same degree that is irreducible and has the generic Galois group.
\item If $0<\kappa<\theta$, there is an absolutely irreducible polynomial $F(T,X)\in\Q[T,X]$ of $X$-degree at least two for which infinitely many $t\in\mathcal A_{\alpha,\kappa}$ give reducible specializations. The polynomial can be chosen of the form $A(X)-T B(X)$ with $A,B\in\Q[X]$ coprime.
\end{enumerate}
No assertion is made for $\kappa=\theta$. If $[\Q(\alpha):\Q]\ge3$, the set $\mathcal A_{\alpha,\kappa}$ is infinite whenever $\theta<\kappa<2$.
\end{theorem}

\begin{proof}
For \textup{(i)}, let $M_F$ be the exceptional thin set in Theorem~\ref{thm:hilbert-prelim}. Since $\mu_{M_F}(\alpha)\le\theta<\kappa$, its intersection with $\mathcal A_{\alpha,\kappa}$ is finite.

For \textup{(ii)}, choose a rational map $f=A/B$ attaining $\theta$, with $A,B\in\Q[X]$ coprime. The polynomial $A(X)-TB(X)$ is absolutely irreducible because it is primitive and linear in $T$ over $\Qbar[X]$. Its degree in $X$ over $\Q(T)$ is $\deg f\ge2$. Since $\kappa<\theta$, infinitely many distinct rational outputs $t=f(x)$ lie in $\mathcal A_{\alpha,\kappa}$. Apart from the output of $x=\infty$ and finitely many degree-drop parameters, each specialization has the rational root $x$ and is therefore reducible.

When $\kappa<2$, every sufficiently late convergent belongs to $\mathcal A_{\alpha,\kappa}$ by \eqref{eq:cf-prelim} and $H(p_n/q_n)\asymp q_n$. This proves the final assertion.
\end{proof}

For $0<\kappa<\theta$, Corollary~\ref{cor:onepoly} even gives a single absolutely irreducible polynomial with the optimal order of growth in every such shrinking interval.

\begin{corollary}\label{cor:sequence-threshold}
Let $t_n\in\Q$ be distinct rational numbers with $H(t_n)\to\infty$. If
\[
 \liminf_{n\to\infty}\frac{-\log|\alpha-t_n|}{\log H(t_n)}
 >\muthin(\alpha),
\]
then, for every fixed irreducible $F(T,X)\in\Q(T)[X]$, all sufficiently large specializations $F(t_n,X)$ are defined, separable of the same degree, irreducible over $\Q$, and have the generic Galois group.
\end{corollary}
\begin{proof}
Choose $\kappa$ strictly between $\muthin(\alpha)$ and the displayed lower limit. Then $t_n\in\mathcal A_{\alpha,\kappa}$ for all sufficiently large $n$, and Theorem~\ref{thm:sharp-windows}\textup{(i)} applies.
\end{proof}

\subsection{Continued fractions and disjoint specializations}

\begin{proposition}\label{prop:avoidance}
Let $\alpha$ be a real algebraic number of degree at least three. For every fixed thin set $M\subset\PP^1(\Q)$, only finitely many ordinary convergents of $\alpha$ belong to $M$.
\end{proposition}

\begin{proof}
Theorem~\ref{thm:degree-profile} gives $\mu_M(\alpha)\le3/2$. The convergents satisfy $|\alpha-p_n/q_n|<q_n^{-2}$ and $H(p_n/q_n)\asymp q_n$. If infinitely many belonged to $M$, then $\mu_M(\alpha)\ge2$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:hilbert-intro}]
Theorem~\ref{thm:hilbert-prelim} includes all undefined, inseparable, degree-drop, and nongeneric specializations in one fixed thin set. Proposition~\ref{prop:avoidance} shows that it contains only finitely many convergents. Choose $N$ larger than their indices.

For a quadratic irrational, one value $k$ in \eqref{eq:quadratic-conic} occurs infinitely often. The polynomial
\[
kY^2-(AT^2+BT+C)\in\Q(T)[Y]
\]
is irreducible because the rational function $(AT^2+BT+C)/k$ is not a square, since its zeros are simple. At every convergent with this value of $k$, the specialization has the rational root $Y=1/q_n$. Thus eventual irreducibility for every fixed polynomial fails in degree two.
\end{proof}

\begin{corollary}\label{cor:disjoint}
Let $L/\Q(T)$ be a finite regular Galois extension with group $G$, and let $\alpha$ be a real algebraic number of degree at least three. For every fixed number field $K$, all sufficiently late convergent specializations $L_n/\Q$ are $G$-extensions linearly disjoint from $K$. Consequently one can choose an infinite subsequence of jointly linearly disjoint specialized $G$-extensions.
\end{corollary}

\begin{proof}
Replace $K$ by its Galois closure. Since $L/\Q(T)$ is regular,
\[
\Gal(LK/\Q(T))\simeq G\times\Gal(K/\Q).
\]
Apply Theorem~\ref{thm:hilbert-intro} to a primitive-element polynomial of $LK/\Q(T)$, after removing the finitely many parameters where this polynomial does not describe the specialization of the compositum. For all sufficiently late convergents the residue field is $L_nK$ of degree $|G|[K:\Q]$. Hence $[L_n:\Q]=|G|$ and $L_n\cap K=\Q$. Choosing $K$ successively as the compositum of the previously selected fields gives the jointly linearly disjoint subsequence.
\end{proof}

\begin{example}\label{ex:S3}
Let $p_n/q_n$ be the convergents of $\sqrt[3]{2}$. Then all sufficiently late polynomials
\[
q_nX^3-q_nX-p_n
\]
are irreducible over $\Q$ with Galois group $S_3$.

Indeed, the generic polynomial $X^3-X-T$ is irreducible over $\Qbar(T)$ because the rational map $X\mapsto X^3-X$ has degree three. Its discriminant is $4-27T^2$, which is not a square even in $\Qbar(T)$. Its geometric and arithmetic Galois groups are therefore both $S_3$, so its splitting extension is regular. Corollary~\ref{cor:disjoint} gives, in addition, eventual linear disjointness from every fixed number field, and a jointly linearly disjoint subsequence. No explicit cutoff for these assertions is supplied.
\end{example}

\begin{example}\label{ex:A5}
There is an alternating-group example associated with the fourth-root sharpness map. Take
\[
 f(t)=\frac{t(3t^4+75)}{5t^4+45}.
\]
Its four critical points are the fourth roots of $15$, each with local degree three, and they are also its branch values. Proposition~\ref{prop:monodromy} therefore gives geometric group $A_5$. The defining polynomial is
\[
 F(T,X)=3X^5-5TX^4+75X-45T.
\]
For the general parameter $D$, direct computation gives
\[
 \disc_X(3X^5-5TX^4+5DX-3DT)
 =21600000D^3(T^4-D)^2.
\]
Since $21600000=1200^2\cdot15$, at $D=15$ this is a square in $\Q(T)$. The arithmetic group is thus contained in $A_5$ and contains the geometric $A_5$. Both groups coincide, so the splitting extension is regular. If $p_n/q_n$ are the convergents of $\sqrt[4]{15}$, all sufficiently late polynomials
\[
 3q_nX^5-5p_nX^4+75q_nX-45p_n
\]
are irreducible with Galois group $A_5$, with the disjointness consequences of Corollary~\ref{cor:disjoint}. Thus the map giving the sharp exponent $6/5$ also yields a regular $A_5$-extension in this example.
\end{example}

\subsection{Consecutive convergents and Jacobians}
For a quadratic target, universal Hilbert specialization fails. A fixed family can nevertheless have a much smaller exceptional set. We illustrate this with the family considered by Zarhin \cite[Example~1.3]{ZarhinHom}. His construction uses Hilbert irreducibility to choose disjoint specializations. Here we prescribe whole blocks of consecutive convergents.

\begin{proposition}\label{prop:morse}
Let $h(X)=X^d-X$ with $d\ge5$ odd. For a real algebraic irrational $\alpha$, put $e=2$ if $\alpha$ is a critical value of $h$, and $e=1$ otherwise. The set of rational $t$ where $h(X)-t$ fails to have group $S_d$ has approximation exponent $2e/d$ at $\alpha$. For $0<\kappa<2e/d$ its count in $\mathcal I(B,\kappa)$ is asymptotic to a positive constant times $B^{2/d-\kappa/e}$, with a power saving in the error.
\end{proposition}
\begin{proof}
The critical points are the roots of $dX^{d-1}=1$, with distinct critical values $-(d-1)X/d$. Thus the finite branch cycles are transpositions. They generate a transitive group, hence $S_d$. Thus the geometric and arithmetic groups both equal $S_d$. The discriminant double cover has $d-1$ simple branch points and genus $(d-3)/2\ge1$. Every proper subgroup other than $A_d$ has index at least $d$. Indeed an action on fewer letters has a nontrivial kernel containing $A_d$. On every quotient, inertia above $\alpha$ has orbits of length at most $e$. The approximation formula and Proposition~\ref{prop:source} now give the required upper bounds after excluding the discriminant cover by Proposition~\ref{prop:positive-genus}.

The root cover $h$ itself gives equality. It has a real preimage because $d$ is odd, and above a real critical value the unique critical preimage is real. Its rational values force reducibility outside the branch locus. Theorem~\ref{thm:groups}, summed over the proper subgroup classes, gives the asymptotic.
\end{proof}

\begin{theorem}\label{thm:blocks}
Fix integers $a\ge1$, $g\ge2$ and $L\ge1$. Write $t_n$ for the convergents of $\sqrt{a^2+1}$ and put $d=2g+1$. For every sufficiently large $n$ the $L$ polynomials
\[
 X^d-X-t_{n+i},\qquad 0\le i<L,
\]
have jointly linearly disjoint splitting fields over $\Q$, each with group $S_d$. If $J_m$ is the Jacobian of the smooth projective model of $y^2=x^d-x-t_m$, then
\[
 \End_{\Qbar}\left(\prod_{i=0}^{L-1}J_{n+i}\right)\simeq \Z^L.
\]
In particular these Jacobians are geometrically simple and pairwise nonisogenous over $\Qbar$.
\end{theorem}
\begin{proof}
Put $\gamma(z)=a+1/(z+a)$. The expansion $\sqrt{a^2+1}=[a;\overline{2a}]$ gives $t_{n+i}=\gamma^i(t_n)$. By Proposition~\ref{prop:morse} the individual groups are $S_d$ for all sufficiently late convergents, since $4/d<2$.

Let $\Delta(T)=\disc_X(X^d-X-T)$. Its $d-1$ zeros are simple and lie in $|z|<1$. The transformation $\gamma$ maps this disk into the half-plane $\Re z>a$ and maps that half-plane into itself. Thus the zero sets of $\Delta\circ\gamma^i$ are pairwise disjoint on $\PP^1$. Each pole has even order $d-1$, so a pole of one factor cannot change the parity of a zero of another. For every nonempty subset $I\subseteq\{0,\ldots,L-1\}$, the double cover
\[
 w^2=\prod_{i\in I}\Delta(\gamma^i(T))
\]
has at least four points of odd order and hence positive genus after normalization. Proposition~\ref{prop:positive-genus} excludes all sufficiently late $t_n$ from its rational image. There are only finitely many subsets to consider. Consequently the discriminants in the block have independent square classes.

To see that the fields are jointly linearly disjoint, proceed by induction. A nontrivial intersection of the next splitting field with the preceding compositum would be Galois over $\Q$. The only proper nontrivial normal subgroup of $S_d$ for $d\ge5$ is $A_d$. Every nontrivial quotient of $S_d$ therefore has a quotient of order two. Thus the next discriminant field would be a quadratic subfield of the preceding compositum. By induction all such fields arise from products of the preceding sign characters, contradicting independence.

Finally, Zarhin's endomorphism theorem \cite[Theorem~2.1]{Zarhin} gives $\End_{\Qbar}J_{n+i}=\Z$, and his homomorphism theorem \cite[Theorem~1.2]{ZarhinHom} gives zero homomorphism groups between distinct factors over $\Qbar$. These give the asserted product ring. Geometric simplicity follows by Poincar\'e complete reducibility.
\end{proof}

For every real algebraic $\alpha$ of degree at least three, Theorem~\ref{thm:hilbert-intro} and Zarhin's theorem likewise give $\End_{\Qbar}J_n=\Z$ for all sufficiently late convergents of $\alpha$. In fact Proposition~\ref{prop:morse} applies even to the fractions $\lfloor q\alpha\rfloor/q$ as $q\to\infty$, since their error is less than $1/q$, their height is $O_\alpha(q)$, and $4/d<1$. This last assertion applies to quadratic irrationals as well.

\subsection{Effective exclusion for a fixed rational cover}\label{sec:effective}
Our use of the classical form of Roth's theorem gives no numerical bound. For a fixed cover we can sometimes substitute a specific irrationality measure at each real preimage.

\begin{proposition}\label{prop:effective-transport}
Let $f\in\Q(X)$ have degree $d\ge2$, and let $\alpha$ be a real algebraic irrational given by its minimal polynomial and a rational isolating interval. Suppose that, for every real $\beta\in f^{-1}(\alpha)$, explicit positive rational numbers $c_\beta,\kappa_\beta$ and an integer $H_\beta\ge1$ are given such that
\[
 |\beta-u|\ge c_\beta H(u)^{-\kappa_\beta}
 \qquad (u\in\Q,\ H(u)\ge H_\beta).
\]
If
\[
 \rho:=\max_{\beta\in f^{-1}(\alpha)\cap\R}
       \frac{e_\beta(f)\kappa_\beta}{d}<2,
\]
then one can compute an upper bound for the denominators of the convergents of $\alpha$ in $f(\PP^1(\Q))$. The same conclusion holds if the real fiber is empty.
\end{proposition}

\begin{proof}
Choose a rational compact interval $I$ containing $[\alpha-1,\alpha+1]$. Every convergent lies in $I$. Algebraic root isolation gives neighborhoods of the real preimages and computable $a_\beta>0$ such that
\[
 |f(u)-\alpha|\ge a_\beta|u-\beta|^{e_\beta(f)}.
\]
The effective height comparison gives a computable $A_f>0$ with $H(f(u))\ge A_fH(u)^d$. Thus, for $s_\beta=e_\beta(f)\kappa_\beta/d$, the assumed bound gives
\[
 |f(u)-\alpha|\ge
 a_\beta c_\beta^{e_\beta(f)} A_f^{s_\beta}
 H(f(u))^{-s_\beta}
\]
on the corresponding neighborhood, except for the finitely many inputs of height below $H_\beta$.

The part of $f^{-1}(I)$ outside these neighborhoods is compact and contains no preimage of $\alpha$. Its output distance from $\alpha$ therefore has a positive computable lower bound, obtained by real algebraic elimination. If the real fiber is empty, a lower bound $\delta>0$ gives $q_n<\delta^{-1/2}$ directly. Otherwise, taking the minimum of the local constants gives
\[
 |t-\alpha|\ge cH(t)^{-\rho},\qquad
 t\in f(\PP^1(\Q))\cap I,
\]
outside an explicitly enumerable finite set. We include the possible finite output $f(\infty)$ in that set.

For a convergent $t=p_n/q_n$, choose a computable $K$ with $H(t)\le Kq_n$. Then
\[
 cH(t)^{-\rho}\le|t-\alpha|<q_n^{-2}\le K^2H(t)^{-2},
\]
so $H(t)^{2-\rho}<K^2/c$. Taking also the heights of the explicitly excluded outputs gives a computable denominator bound. Exact interval arithmetic then computes the convergents until their denominators exceed it.
\end{proof}

To preserve the whole Galois group, every exceptional cover must be controlled. Exclusion from the rational-root cover alone need not suffice. In the next example, a simple cubic resolvent supplies the additional step.

\begin{proposition}\label{prop:effective-S4}
Let $p_n/q_n$ be the ordinary convergents of $\sqrt[3]{2}$, indexed from $n=0$. For $n\ge0$, the polynomial
\[
 q_nX^4-2p_nX^3+4q_nX-2p_n
\]
has Galois group $S_4$ if and only if $n\notin\{0,1,2,8\}$. Thus one may take $N=9$ in Theorem~\ref{thm:hilbert-intro} for $\alpha=\sqrt[3]{2}$ and $F(T,X)=X^4-2TX^3+4X-2T$.
\end{proposition}

Appendix~\ref{app:effective} proves the statement using Bennett's explicit inequality \cite[equation~(4)]{Bennett} and a finite calculation below a proved height bound. The largest transported exponent is $3(5/2)/4=15/8<2$, as in Proposition~\ref{prop:effective-transport}. This quartic comes from McMullen's map, not from the Jacobian family. Its generic splitting extension has geometric group $A_4$ and arithmetic group $S_4$, so it is not regular and Corollary~\ref{cor:disjoint} does not apply.

\section{Further questions}
For each $e\ge8$ the curve $Y_e$ has genus at least two. Its rational points over infinity are explicit. Are there rational points over $j\ne0,1728,\infty$ that give a least degree $2e-1$? Even the case $e=8$, a curve of genus two, would decide whether $16/15$ occurs. A different question is whether the quartics of exponent exactly $1$ have density one. Theorem~\ref{thm:density} controls each finite range of degrees, while a density statement for equality would require control of the union as the degree increases.

There is also an endpoint question for each fixed cover. The bound $N_M(B,\theta)=O(1)$ at $\theta=\muthin(\alpha)$ allows different approximants at different scales. The spacing argument still applies with radius $2^\theta B^{-\theta}$. Summing over dyadic height ranges therefore gives $O(\log B)$ points of height at most $B$ satisfying $|t-\alpha|<H(t)^{-\theta}$ in a fixed thin set. It would be interesting to determine the order of this count for the extremal maps in degrees three and four.

\appendix
\section{The exceptional convergents for a quartic family}\label{app:effective}
We prove Proposition~\ref{prop:effective-S4}. Throughout this appendix put
\[
 \alpha=\sqrt[3]{2},\qquad
 F(t,X)=X^4-2tX^3+4X-2t,\qquad
 R(x)=\frac{x(x^3+4)}{2(x^3+1)}.
\]
The relation $F(t,x)=0$ is equivalent to $t=R(x)$. Thus the generic polynomial is irreducible, since $R$ has degree four.

\subsection{The cubic resolvent}
The cubic resolvent associated with the three partitions of four roots into two pairs, and the discriminant, are
\[
 r_t(Z)=Z^3+8t^3-16,\qquad
 \disc_X F(t,X)=-1728(t^3-2)^2.
\]
A rational root $Z$ of $r_t$ would give $(Z/2)^3+t^3=2$. The classical theorem on three rational cubes in arithmetic progression implies that $s^3+t^3=2$ has only the rational solution $(1,1)$ \cite[Corollary~3]{GJ}. Hence $r_t$ is irreducible for $t\in\Q\setminus\{1\}$.

For such $t$, a factorization of $F(t,X)$ without a rational root would have type $(2,2)$, fixing a pair-partition and giving a rational root of the resolvent. Thus absence of a rational root implies irreducibility. The transitive group on the four roots has order divisible by four and, by irreducibility of the resolvent, also by three. It is therefore $A_4$ or $S_4$, and the negative discriminant excludes $A_4$. Consequently it suffices to exclude rational roots. The same calculation over $\Q(T)$ gives generic group $S_4$, since the function $16-8T^3$ has simple zeros, so is not a cube. Over $\Qbar(T)$ the resolvent is still irreducible, whereas the discriminant is a square. The geometric group is $A_4$.

\subsection{A bound for rational-root exceptions}
The convergents satisfy $5/4\le p_n/q_n\le4/3$ for $n\ge1$. Bennett's explicit estimate \cite[equation~(4)]{Bennett} is
\[
 \left|\alpha-\frac ab\right|>\frac1{4b^{5/2}}
 \qquad(a,b\in\Z_{>0}).
\]
Suppose that $t=p_n/q_n=R(a/b)$, where $a/b$ is reduced and $b>0$. Before cancellation, the numerator and denominator are
\[
 a(a^3+4b^3),\qquad 2b(a^3+b^3).
\]
Their positive greatest common divisor $\delta$ divides $6$. Indeed, a prime dividing $b$ cannot divide the numerator. An odd common prime cannot divide $a$ either, since it would then not divide $a^3+b^3$. It must therefore divide both $a^3+4b^3$ and $a^3+b^3$, and hence their difference $3b^3$. The only possibility is $3$. A common factor $2$ can occur only when $a$ is even and $b$ is odd, in which case its valuation in the denominator is one. If $3$ is common, then $a,b$ are units at $3$ and $a+b\equiv0\pmod3$. Hence $9\mid a^3+b^3$, while $a^3+4b^3$ has valuation one. In particular, for $x=a/b$ the reduced denominator is
\begin{equation}\label{eq:effective-denominator}
 q_n=\frac{2b^4|x^3+1|}{\delta},\qquad \delta\mid6.
\end{equation}
The error and derivative identities are
\[
 R(x)-\alpha=\frac{(x-\alpha)^3(x+\alpha)}{2(x^3+1)},
 \qquad R'(x)=\frac{(x^3-2)^2}{2(x^3+1)^2}.
\]
A nonnegative preimage of $t\in[5/4,4/3]$ lies in $[1,2]$. The only negative preimages of positive parameters lie in $(-\sqrt[3]{4},-1)$. The derivative is positive there, and
\[
 R(-4/3)=88/111<5/4,\qquad
 R(-5/4)=655/488>4/3.
\]
Thus a negative preimage belongs to $[-4/3,-5/4]$. Here $|x-\alpha|>5/2$ and $2|x^3+1|<3$, so $|t-\alpha|>5|x+\alpha|$. On this branch an elementary norm bound suffices. Indeed, $a^3+2b^3$ is a nonzero integer and $x^2-\alpha x+\alpha^2<6$, whence
\[
 |x+\alpha|
 =\frac{|a^3+2b^3|}{b^3(x^2-\alpha x+\alpha^2)}
 >\frac1{6b^3}.
\]
Also \eqref{eq:effective-denominator} gives $q_n\ge61b^4/192>b^4/4$. The convergent inequality would therefore imply
\[
 \frac5{6b^3}<|t-\alpha|<\frac{16}{b^8},
 \qquad b^5<\frac{96}{5}.
\]
This is impossible for $b\ge2$, and there is no integer in the interval for $b=1$. This excludes the negative branch.

On the positive branch $1\le x\le2$, we have $|t-\alpha|>|x-\alpha|^3/8$ and $q_n\ge 2b^4/3$. Comparing with $|t-\alpha|<q_n^{-2}$ gives
\begin{equation}\label{eq:input-bound}
 b^8|x-\alpha|^3<18.
\end{equation}
Bennett's inequality now yields $\sqrt b<1152$, so $b<1327104$.

\subsection{Excluding the remaining inputs}
Suppose first that $b\ge12$. By \eqref{eq:input-bound}, $|x-\alpha|<1/(2b^2)$. Legendre's criterion \cite{HardyWright} makes $x$ a convergent $p_j/q_j$ of $\alpha$. The continued fraction begins with
\[
 [1;3,1,5,1,1,4,1,1,8,1,14,1,10,2,\ldots].
\]
Indeed the last two fractions of this prefix are $1054215/836731$ and $2204819/1749966$. The last fraction and the mediant of these two fractions have cubes on opposite sides of $2$, as required. Since $q_{14}=1749966$, we have $3\le j\le13$. By \eqref{eq:cf-prelim},
\[
 |x-\alpha|>\frac{1}{(a_{j+1}+2)b^2},\qquad
 b^2<18(a_{j+1}+2)^3\le18\cdot16^3.
\]
Thus $b<272$, so $j\le6$ since $q_7=277$. For $j=3,4,6$ the next partial quotient is one, forcing $b^2<486$ although $b\ge q_3=23$. For $j=5$ we have $x=63/50$. Since $\alpha<1.259922$, we get $b^8|x-\alpha|^3>50^8(78/10^6)^3>18$.

For $5\le b\le11$, separation from $5/4$ gives $|x-\alpha|>1/(4b)-1/100$. Hence
\[
 b^8|x-\alpha|^3>b^5(25-b)^3/10^6\ge25,
\]
again impossible. Among reduced fractions in $[1,2]$ with $b\le4$, only
\[
 1,\quad 2,\quad 3/2,\quad 4/3,\quad 5/4
\]
satisfy \eqref{eq:input-bound}. Their images are $5/4,4/3,177/140,344/273,635/504$, respectively. The third and fourth violate the convergent inequality, as is seen already from $\alpha<1.259922$. The other three are $t_2,t_1,t_8$. Finally $t_0=1$ gives a rational resolvent root. This proves Proposition~\ref{prop:effective-S4}.

\section*{Declaration of generative AI use}
OpenAI ChatGPT and Codex were used in formulating conjectures, developing and checking proofs, performing symbolic and numerical calculations, searching the literature, and drafting and revising the manuscript. The mathematical arguments and the finite calculations are presented here for independent scrutiny.


\begin{thebibliography}{99}
\raggedright

\bibitem{Bennett}
M.~A.~Bennett, \emph{Effective measures of irrationality for certain algebraic numbers}, J. Austral. Math. Soc. Ser.~A \textbf{62} (1997), no.~3, 329--344. \href{https://doi.org/10.1017/S144678870000104X}{doi:10.1017/S144678870000104X}.

\bibitem{BH}
M.~Bhargava and W.~Ho, \emph{Coregular spaces and genus one curves}, Cambridge J. Math. \textbf{4} (2016), 1--119. \href{https://doi.org/10.4310/CJM.2016.v4.n1.a1}{doi:10.4310/CJM.2016.v4.n1.a1}.

\bibitem{BST}
M.~Bhargava, A.~Shankar, T.~Taniguchi, F.~Thorne, J.~Tsimerman, and Y.~Zhao, \emph{Bounds on $2$-torsion in class groups of number fields and integral points on elliptic curves}, J. Amer. Math. Soc. \textbf{33} (2020), 1087--1099. \href{https://doi.org/10.1090/jams/945}{doi:10.1090/jams/945}.

\bibitem{Bilu}
Y.~Bilu, \emph{A note on universal Hilbert sets}, J. Reine Angew. Math. \textbf{479} (1996), 195--203. \href{https://doi.org/10.1515/crll.1996.479.195}{doi:10.1515/crll.1996.479.195}.

\bibitem{Bogatyrev}
A.~B.~Bogatyr\"ev, \emph{How many Zolotar\"ev fractions are there?}, Constr. Approx. \textbf{46} (2017), no.~1, 37--45. \href{https://doi.org/10.1007/s00365-017-9366-6}{doi:10.1007/s00365-017-9366-6}.

\bibitem{BG}
E.~Bombieri and W.~Gubler, \emph{Heights in Diophantine Geometry}, New Mathematical Monographs, vol.~4, Cambridge University Press, Cambridge, 2006.

\bibitem{BPW}
D.~Bonolis, L.~B.~Pierce, and K.~Woo, \emph{Counting points in thin sets: A survey}, preprint (2026), \href{https://arxiv.org/abs/2603.23334}{arXiv:2603.23334}.

\bibitem{BN}
Y.~Bugeaud and K.~D.~Nguyen, \emph{Some arithmetical properties of convergents to algebraic numbers}, Pacific J. Math. \textbf{326} (2023), no.~1, 17--36. \href{https://doi.org/10.2140/pjm.2023.326.17}{doi:10.2140/pjm.2023.326.17}.

\bibitem{BCSSV}
T.~Buggenhout, R.~Cluckers, P.~Salberger, T.~Santens, and F.~Vermeulen, \emph{Serre's question on thin sets in projective space}, preprint, \href{https://arxiv.org/abs/2506.13471}{arXiv:2506.13471}.

\bibitem{CD}
A.~Castillo and R.~Dietmann, \emph{On Hilbert's irreducibility theorem}, Acta Arith. \textbf{180} (2017), 1--14. \href{https://doi.org/10.4064/aa8380-2-2017}{doi:10.4064/aa8380-2-2017}.

\bibitem{CZ}
P.~Corvaja and U.~Zannier, \emph{Diophantine equations with power sums and universal Hilbert sets}, Indag. Math. (N.S.) \textbf{9} (1998), no.~3, 317--332.

\bibitem{CF}
J.~E.~Cremona and T.~A.~Fisher, \emph{On the equivalence of binary quartics}, J. Symbolic Comput. \textbf{44} (2009), 673--682. \href{https://doi.org/10.1016/j.jsc.2008.09.004}{doi:10.1016/j.jsc.2008.09.004}.

\bibitem{DZG}
P.~D\`ebes and U.~Zannier, \emph{Hilbert's irreducibility theorem and $G$-functions}, Math. Ann. \textbf{309} (1997), no.~3, 491--503. \href{https://doi.org/10.1007/s002080050124}{doi:10.1007/s002080050124}.

\bibitem{DZ}
P.~D\`ebes and U.~Zannier, \emph{Universal Hilbert subsets}, Math. Proc. Cambridge Philos. Soc. \textbf{124} (1998), no.~1, 127--134. \href{https://doi.org/10.1017/S0305004197001849}{doi:10.1017/S0305004197001849}.

\bibitem{Duke}
W.~Duke, \emph{Integral and rational representations of forms}, Journal of Experimental Mathematics \textbf{1} (2025), no.~1, 23--35. \href{https://doi.org/10.56994/JXM.001.001.002}{doi:10.56994/JXM.001.001.002}.

\bibitem{Faltings}
G.~Faltings, \emph{Endlichkeitss\"atze f\"ur abelsche Variet\"aten \"uber Zahlk\"orpern}, Invent. Math. \textbf{73} (1983), 349--366. \href{https://doi.org/10.1007/BF01388432}{doi:10.1007/BF01388432}.

\bibitem{FW}
M.~Filaseta and R.~Wilcox, \emph{An explicit dense universal Hilbert set}, Math. Proc. Cambridge Philos. Soc. \textbf{167} (2019), no.~3, 531--547. \href{https://doi.org/10.1017/S0305004118000452}{doi:10.1017/S0305004118000452}.

\bibitem{GJ}
E.~Gonz\'alez-Jim\'enez, \emph{Three cubes in arithmetic progression over quadratic fields}, Arch. Math. (Basel) \textbf{95} (2010), no.~3, 233--241. \href{https://doi.org/10.1007/s00013-010-0166-5}{doi:10.1007/s00013-010-0166-5}.

\bibitem{HardyWright}
G.~H.~Hardy and E.~M.~Wright, \emph{An Introduction to the Theory of Numbers}, 6th ed., revised by D.~R.~Heath-Brown and J.~H.~Silverman, Oxford University Press, Oxford, 2008.

\bibitem{HdS}
Z.~Huang and N.~de Saxc\'e, \emph{Local distribution of rational points in flag varieties}, preprint, \href{https://arxiv.org/abs/2510.09954}{arXiv:2510.09954}.

\bibitem{KS}
D.~Krumm and N.~Sutherland, \emph{Galois groups over rational function fields and explicit Hilbert irreducibility}, J. Symbolic Comput. \textbf{103} (2021), 108--126. \href{https://doi.org/10.1016/j.jsc.2019.11.003}{doi:10.1016/j.jsc.2019.11.003}.

\bibitem{LO}
F.~Liu and B.~Osserman, \emph{The irreducibility of certain pure-cycle Hurwitz spaces}, Amer. J. Math. \textbf{130} (2008), no.~6, 1687--1708.

\bibitem{MR}
D.~McKinnon and M.~Roth, \emph{Seshadri constants, Diophantine approximation, and Roth's theorem for arbitrary varieties}, Invent. Math. \textbf{200} (2015), no.~2, 513--583. \href{https://doi.org/10.1007/s00222-014-0540-1}{doi:10.1007/s00222-014-0540-1}.

\bibitem{McMullen}
C.~McMullen, \emph{Families of rational maps and iterative root-finding algorithms}, Ann. of Math. (2) \textbf{125} (1987), 467--493. \href{https://doi.org/10.2307/1971408}{doi:10.2307/1971408}.

\bibitem{Milne}
J.~S.~Milne, \emph{Elliptic Curves}, 2nd ed., World Scientific, Hackensack, NJ, 2021.

\bibitem{Muller}
P.~M\"uller, \emph{Finiteness results for Hilbert's irreducibility theorem}, Ann. Inst. Fourier (Grenoble) \textbf{52} (2002), no.~4, 983--1015. \href{https://doi.org/10.5802/aif.1907}{doi:10.5802/aif.1907}.

\bibitem{Pakovich}
F.~Pakovich, \emph{On iterates of rational functions with maximal number of critical values}, J. Anal. Math. \textbf{156} (2025), no.~1, 213--251. \href{https://doi.org/10.1007/s11854-025-0386-z}{doi:10.1007/s11854-025-0386-z}.

\bibitem{Roth}
K.~F.~Roth, \emph{Rational approximations to algebraic numbers}, Mathematika \textbf{2} (1955), no.~1, 1--20; corrigendum, \textbf{2} (1955), no.~2, 168. \href{https://doi.org/10.1112/S0025579300000644}{doi:10.1112/S0025579300000644}.

\bibitem{Scherbak}
I.~Scherbak, \emph{Rational functions with prescribed critical points}, Geom. Funct. Anal. \textbf{12} (2002), 1365--1380. \href{https://doi.org/10.1007/s00039-002-1365-4}{doi:10.1007/s00039-002-1365-4}.

\bibitem{SerreMW}
J.-P.~Serre, \emph{Lectures on the Mordell--Weil Theorem}, 3rd ed., translated and edited by M.~Brown from notes by M.~Waldschmidt, Aspects of Mathematics, Vieweg, Braunschweig, 1997.

\bibitem{Silverman}
J.~H.~Silverman, \emph{The Arithmetic of Elliptic Curves}, 2nd ed., Graduate Texts in Mathematics, vol.~106, Springer, New York, 2009.

\bibitem{Stacks}
The Stacks Project Authors, \emph{The Stacks Project}, Section~53.12, Riemann--Hurwitz, \url{https://stacks.math.columbia.edu/tag/0C1B}.

\bibitem{Zarhin}
Yu.~G.~Zarhin, \emph{Hyperelliptic Jacobians without complex multiplication}, Math. Res. Lett. \textbf{7} (2000), no.~1, 123--132. \href{https://doi.org/10.4310/MRL.2000.v7.n1.a11}{doi:10.4310/MRL.2000.v7.n1.a11}.

\bibitem{ZarhinHom}
Yu.~G.~Zarhin, \emph{Homomorphisms of hyperelliptic Jacobians}, Proc. Steklov Inst. Math. \textbf{241} (2003), 79--92. \href{https://arxiv.org/abs/math/0301173}{arXiv:math/0301173}.

\end{thebibliography}
\end{document}